\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[T1]{fontenc}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Prime Factors, Optimal State Costs and a Tree-Diameter Classification for Explicit Permutation Division},pdfauthor={Nuutti Kuosa}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\PP}{\mathsf P}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\sharpP}{\#\mathsf{P}}

\newcommand{\sol}{\mathcal Q}
\renewcommand{\epsilon}{\varepsilon}

\title{Prime Factors, Optimal State Costs\\and a Tree-Diameter Classification\\for Explicit Permutation Division}
\author{Nuutti Kuosa}
\date{14 December 2026}
\begin{document}
\maketitle

\begin{abstract}
Given two permutations by their successor tables, we ask whether one
divides the other under the direct product and count the quotient
isomorphism classes. We prove two results. First, we determine the
worst-case number of states needed to encode a 3-CNF model count
up to a positive integer factor in one division instance.
With at most $k\ge2$ distinct primes per divisor period, the optimal
exponent is $2+1/(k-1)$ for squarefree periods and $2+1/(2k-3)$ with
arbitrary powers. The first saving is from $5/2$ to $7/3$ at three primes.

Second, put one cycle of length $pq$ on each edge of a tree of
distinct odd primes. At diameter one or two both tasks take polynomial
time. At every fixed diameter at least four they are $\NP$-complete
and parsimoniously $\sharpP$-complete, respectively. At diameter three
they are intermediate under polynomial-time Turing reductions if
$\NP\not\subseteq\mathrm{QP}$. More precisely, for these double stars
polynomial-time decision is equivalent to deterministic 3-SAT time
$\ell^{O(\log\log\ell)}$ on $\ell$-bit inputs. Exact counting has the
same criterion with counting 3-SAT. With unrestricted explicit targets,
double stars and prime-square divisors reduce to one another in
polynomial time while preserving the exact count in a single instance.
If every target period must divide the lcm of the divisor periods,
such a reduction exists only from prime squares to double stars.
\end{abstract}

\section{Two questions about prime factors}
If every divisor cycle has prime length, division takes polynomial
time~\cite[Sections~4--5]{bcpr}. Allowing just two primes in each
length already suffices to encode 3-SAT. We ask how many states such
an encoding needs, and how the answer to division changes when the
same primes occur together in different patterns. The second question
has three different outcomes even when these patterns form a tree.

\paragraph{Model.}
Both inputs $A,B$ are nonempty permutations. Write $C_a$ for a cycle of
length $a$ and use addition for disjoint union. The synchronous product
maps $(i,j)$ to $(A(i),X(j))$ in $AX$. A pair of points on cycles of
lengths $a,t$ returns after $\lcm(a,t)$ steps, so
\[
                     C_aC_t=\gcd(a,t)C_{\lcm(a,t)}.
\]
We write $AX=B$ for isomorphism. Every finite system $X$ in such an
equality must be a permutation, since the product is surjective.
A quotient class is determined by its histogram $(x_t)$ of cycle
multiplicities. Write $\sol(A,B)$ for the number of these classes.
The problem asks for existence, one quotient or this exact number.

Put $N=|A|+|B|$ in states. Explicit successor tables use
$O(N\log(2N))$ bits. We count bit operations. Only where specified do
we use binary lists of distinct cycle lengths with their multiplicities.
An \emph{anchor} here is any distinct cycle length in $A$, including
one divisible by another. Its \emph{support} is its set of prime divisors.
We use $\supp A$ for the set of lengths and
$k(A)=\max_{a\in\supp A}\omega(a)$ for the maximum support size.
When all lengths are squarefree products of two primes, the
\emph{prime graph} has those primes as vertices and the supports as
edges. Repeating a length creates no new edge.

Our source is 3-CNF with clauses of width at most three, $n$
individually declared variables (including unused ones), $m$ clauses
and $T=n+m+3$. Its bit length lies between $\Omega(T)$ and
$O(T\log T)$ in the usual encoding. Write $\#F$ for the number of
satisfying assignments. Logs are natural unless a base is indicated.

\subsection{Hardness at two primes}

\begin{theorem}\label{th:main}
For explicit permutations, division is $\NP$-complete and counting is
$\sharpP$-complete under parsimonious polynomial-time reductions, already
under all of the following restrictions.
\begin{enumerate}
\item Every divisor period occurs once and has exactly two distinct prime
factors, both odd, each to exponent one.
\item The graph whose vertices are the primes and whose edges are the
divisor periods is a star forest.
\item Every target period divides the least common multiple of the
divisor periods.
\item The input can include explicit quotients for $2B$ and $3B$ by $A$.
In particular $A$ divides every integer multiple $mB$ with $m\ge2$.
\end{enumerate}
Here a multiple of $B$ denotes a disjoint union of copies.
For any fixed rational $0<\alpha\le1$ one can arrange maximum degree
$O((\log N)^\alpha)$ and $N\le T^{2+1/\alpha+o(1)}$.
In particular $\alpha=1$ gives $T^{3+o(1)}$ states.
\end{theorem}

For squarefree periods with $k(A)\le1$, Section~\ref{sec:upper}
also gives polynomial-time exact counting. Thus two is the smallest
hard bound \emph{among squarefree divisors} unless $\PP=\NP$.
The forest in Theorem~\ref{th:main} has pathwidth at most one.
Its degrees may grow. This graph records overlap of primes in the
divisor, independently of the incidence graph of the linear system
for the histogram.

\subsection{First main result. The cost of preserving the answer}

For a map from formulas to a single pair $(A_F,B_F)$, let $S(T)$
be the maximum output state count on formulas of size at most $T$.
Call the map \emph{count-scaling} if for every $F$ with $\#F>0$ the
output count is a positive integer multiple of $\#F$. Even this
one-sided requirement forces many states. The matching constructions
are polynomial-time and parsimonious, including on unsatisfiable formulas.

\begin{table}[!ht]
\centering\small
\caption{The state exponent $\gamma$ and the exponent $\theta$ in
the time bound $2^{N^{\theta+o(1)}}$. Only the former is asserted
to be unconditionally optimal for the reductions above.}
\label{tab:cost}
\begin{tabular}{@{}lcc@{}}
\toprule
Divisor periods & $\gamma$ & $\theta$\\
\midrule
At most two primes, any powers & $3$ & $1/3$\\
At most three primes, squarefree & $5/2$ & $2/5$\\
At most three primes, any powers & $7/3$ & $3/7$\\
At most $k$ primes, squarefree & $2+1/(k-1)$ & $(k-1)/(2k-1)$\\
At most $k$ primes, any powers & $2+1/(2k-3)$ & $(2k-3)/(4k-5)$\\
Unrestricted & $2$ & $1/2$\\
\bottomrule
\end{tabular}
\end{table}

The two exponents in Table~\ref{tab:cost} are reciprocals.
For two primes, a formula of size $T$ needs roughly $T^3$ states
in the worst case, while the logarithm of each block count is at
most $N^{1/3+o(1)}$. The following theorem also describes the
effect of overlap.
Let $\Delta$ be the largest number of distinct supports containing
one prime and $\mu$ the analogous number containing a given pair of
distinct primes. Let $E$ be the largest exponent of a prime in any
anchor. Empty maxima are zero. Different labels on the same support
count just once towards $\Delta$ and $\mu$.

\begin{theorem}[State cost and block bound]\label{th:size}
Fix $k\ge2$ and require $k(A)\le k$. Optionally impose any of
\[
 \Delta\le(\log N)^{a+o(1)},\qquad
 \mu\le(\log N)^{c+o(1)},\qquad
 E\le(\log N)^{\rho+o(1)}
\]
for fixed rationals $a,c\ge0$, $0\le\rho\le1$. These bounds apply
uniformly to families as $N$ grows. Drop an omitted degree or pair
term from the minimum below. Take $\rho=1$ without a power bound
and $\rho=0$ for squarefree anchors. Set
\[
 \delta=\min\{a,\,1+c,\,k-1+(k-2)\rho\},\qquad
 \theta=\frac{\delta}{1+2\delta}.
\]
\begin{enumerate}
\item Decision, construction and exact counting take
$2^{N^{\theta+o(1)}}$ bit operations in polynomial space for an
arbitrary explicit target. Every prime factor of a positive
$\sol(A,B)$ is at most $2^{N^{\theta+o(1)}}$.
\item If $\delta>0$, every count-scaling map obeying these restrictions
satisfies $S(T)\ge T^{\gamma-o(1)}$, where
$\gamma=1/\theta=2+1/\delta$. A parsimonious reduction attains
$S(T)\le T^{\gamma+o(1)}$. It uses distinct odd anchors, each with exactly $k$ distinct prime factors, and target
periods dividing their least common multiple. For $\delta\le k-1$
the attaining anchors can be squarefree.
\item If $\delta=0$, no polynomial-size count-scaling map exists.
\item With no bound on $k(A)$ and no other restrictions, part 1 holds
with $\theta=1/2$. Every count-scaling map has $S(T)\ge T^{2-o(1)}$.
A parsimonious reduction attains $S(T)\le T^{2+o(1)}$ using distinct
odd squarefree anchors with a growing number of prime factors.
\end{enumerate}
\end{theorem}

For example, with $k=3$ each of the bounds $a$, $1+c$ and $2+\rho$
can be the limiting term. Bounded exponents give the squarefree
answer. Unbounded powers alone do not guarantee the saving either.
If every pair occurs together in only a bounded number of supports,
then $\delta\le1$. The constructions meet the stated asymptotic
bounds. No attainment is intended for every subclass satisfying them.

\paragraph{Where the exponents come from.}
Consider fixed $k$ and $\delta>0$. At most
$(\log N)^{1+\delta+o(1)}$ primes are needed to describe the choices
in one independent block. For $1\le y\le N$ at most
$y^{\delta/(1+\delta)}N^{o(1)}$ indices up to $y$ use just these
primes. At most $N/y$ larger indices occur in one solution of the
block. Taking $y=N^{(1+\delta)/(1+2\delta)}$ balances the bounds
and leaves at most $N^{\theta+o(1)}$ nonzero entries.
If the formula has a prime number of models, some block count must
contain that prime as a factor. Primes of bit length proportional to
$T$ thus force $N\ge T^{1/\theta-o(1)}$ in the worst case.

Conversely, we route bits along $T^{1+o(1)}$ lines. An address uses
about $\log T/(\delta\log\log T)$ letters, each represented by a
prime of size at most $(\log T)^{1+\delta+o(1)}$. This gives a state
budget of $T^{1+1/\delta+o(1)}$ per line, hence $T^{2+1/\delta+o(1)}$
in total. With two primes and no further restrictions, $\delta=1$. At three primes, allowing
powers can raise $\delta$ from two to three.

\paragraph{Running time.}
The size obstruction does not rule out a faster general algorithm.
Section~\ref{sec:transfer} gives a separate, two-way comparison.
For instance, on the two-prime class a decision algorithm taking
$2^{N^{0.30+o(1)}}$ time exists exactly when 3-SAT admits
$2^{T^{0.90+o(1)}}$ time. For exact counting the Boolean problem is
counting 3-SAT assignments. No hardness hypothesis is needed to
prove these equivalences.

\subsection{Second main result. A classification by tree diameter}

Label the vertices of a tree by distinct odd primes and put exactly
one cycle $C_{pq}$ in $A$ for each edge $pq$, with no other cycles.
Keep the target $B$ arbitrary and explicit. Table~\ref{tab:tree}
summarizes Theorem~\ref{th:diam} for each fixed diameter $D$. A path
of length three, for example, has periods $pq,qr,rs$. At the same
diameter one can add arbitrarily many leaves at the two central
vertices $q,r$. It is this whole family of double stars that the
middle row describes.

The last row concerns the full class at each fixed diameter.
For example, joining two star centres through a new vertex gives a
tree of diameter four with a vertex cover of size two. Such trees
admit the compression of Section~\ref{sec:smallcover}. The hardness
construction for the last row uses trees of unbounded vertex-cover
number.

\begin{table}[ht]
\centering\small
\caption{Explicit division on trees of primes. Only the middle row
uses $\NP\not\subseteq\mathrm{QP}$. Intermediacy is with respect
to polynomial-time Turing reductions.}
\label{tab:tree}
\begin{tabular}{@{}lll@{}}
\toprule
Diameter & Decision & Exact counting\\
\midrule
$1$ or $2$ & $\PP$ & $\mathsf{FP}$\\
$3$ & $\NP$-intermediate & $\sharpP$-intermediate\\
Each fixed $D\ge4$ & $\NP$-complete & Parsimoniously $\sharpP$-complete\\
\bottomrule
\end{tabular}
\end{table}

The middle row has an unconditional characterization. Polynomial-time
decision for double stars is equivalent to deterministic 3-SAT time
$\ell^{O(\log\log\ell)}$ on $\ell$-bit inputs. Replacing both tasks
by exact counting gives the second equivalence. If the respective
Boolean time bound fails, the division task is intermediate. The
converse holds as well. In fact, hardness alone would already imply
a polynomial algorithm for the corresponding Boolean task.

The reason is a match between two sizes. A double-star instance on
$N$ states splits into independent formulas of at most
$\exp(O(\log N/\log\log N))$ bits each. In the other direction we
encode one $\ell$-bit formula on a double star using
$\exp(O(\log\ell\log\log\ell))$ states. Composing these bounds costs
only polynomially many states. The two directions also explain why
a polynomial-time reduction in the binary model need not establish
hardness for explicit tables.

\subsection{Earlier work and proof strategy}
Bridoux et al.~\cite[Theorem~1 and Sections~3--5]{bcpr} develop
support enumeration and decomposition for sums of cycles. Their
algorithm runs in polynomial time for each fixed divisor. The
number of divisor lengths grows in our hard families. The hardness
construction in~\cite{division} uses pairwise coprime squarefree
periods and $T^{5+o(1)}$ states. Its binary prime-square result
allows large cycles described by short lists. Here every state is
charged. The later one-address construction~\cite[Theorem~5.1]{factor}
already achieves $T^{3+o(1)}$ states with pairwise coprime periods.
It does not bound the number of primes in a period by two.

Bridoux et al.~\cite[Sections~5--6]{bcpr} left open whether explicit
division takes polynomial time when the divisor periods are powers
of distinct primes. For this family, counting takes polynomial time
if both the multiplicity threshold and the number of rows above it
per anchor projection are bounded by constants~\cite[Corollary~5.1]{rank}.
Already for prime squares, binary lists give hardness and explicit
tables give a quasipolynomial-time equivalence~\cite[Corollaries~7--8]{division}.

The polynomial-time criterion for double stars applies to the precise
question of Bridoux et al. The upper bound in Section~\ref{sec:smallcover}
covers all $k(A)\le1$, and the prime-square family used for the converse
is a primitive set of prime powers, one per prime. Whether the Boolean
time bound holds remains open. Corollaries~\ref{cor:tags}
and~\ref{cor:lcm-asymmetry} show how restricting target periods
changes the reductions that preserve exact counts.

The Boolean time scale and short-query argument already occur for
two divisor cycles~\cite[Theorem~1.1, Lemma~2.1 and Corollary~8.1]{two}.
The extension following that corollary allows a fixed number of
distinct divisor lengths. In a double star only the number of
centres is fixed. The number of lengths and the number of target
periods may both grow. This also distinguishes the setting from
Rolland's algorithm with the shortest divisor period and the number
of target component types fixed~\cite[Theorem~4.43]{rolland}.
Here a small vertex cover bounds the number of relevant primes.
In the reverse direction, a congruence at the intersection of a
row and a column forbids a prescribed pair while giving exactly one
lift to every allowed pair. This realizes the Boolean encoding with
one cycle per edge.

We reuse the fixed-point projections of~\cite{division,two}, the
interval construction of~\cite{division} and the permutation routing,
planes, lanes and sign tests of~\cite[Section~5]{factor}. Here many
leaves share the same centre. One bit is placed on a line varying a
whole bundle of leaves. A lane records an entire block of letters
and a separate line through each visited point enforces equality
during a change. This allows paths to share primes without identifying
unrelated bits. Sections~\ref{sec:line}--\ref{sec:budget} prove the
star-forest result. Section~\ref{sec:powers} uses opposite exponent
thresholds to create additional directions at a common parent.

For the converse, a free coordinate of the quotient must hit every
anchor. Damaschke and Molokov~\cite{dm} bound the union of small
minimal hitting sets in ordinary hypergraphs. With prime powers, the
same vertex can hit one anchor and miss another on the same support.
We prove a bound that retains the levels, compare the two-vertex
case with Directed Power Vertex Cover~\cite{dpvc}, and use the bound
to split the solution set. The prime-divisor argument of
\cite[Appendix~B]{rank} then gives a quantitative state lower bound.
It is the size of one independent part that matters, even when the
whole answer is much larger.

\section{Representing bits by lines}\label{sec:line}

The construction has three steps. We encode one bit at a private
coordinate, make linear tests where several bits meet, then use a
guard cycle to turn interval bounds into nonnegative cycle counts.
We postpone the estimate of the number of states.
It uses only squarefree periods. Give every node of a rooted forest
a distinct odd prime, and write $p(S)$ for the product of the primes
in a set $S$, including $p(\varnothing)=1$. All root-to-leaf paths
have $k$ nodes. Each nonleaf node has at least two children. Every
parent $j$ of leaves has a bundle $L_j$ of leaf children. Write $J$ for
the set of such parents. There is also a separate guard $G$, the product
of $k$ new distinct odd primes. Take
\[
        A=C_G+\sum_{\text{root-to-leaf paths }e} C_{p(e)} .
\]
When $k=2$ these are precisely ordinary stars and an isolated edge.
All paths are distinct, and the number of forest primes in any path is $k$.

\paragraph{Points and lines.}
A grid point $t=(t_j)_{j\in J}$ chooses a proper subset $t_j\subsetneq L_j$
in every bundle. Empty subsets are allowed. A line in direction $j$
fixes all the other choices. A specified collection of active lines carries
one Boolean variable $b_\ell$ per line. At a point we may select some
of the active lines through it. A pair test requires different bits.
A triple test requires at least one of the three bits to be one.
Other lines through that point do not participate. For a line in
direction $j$ denote by $r(j)$ its tree root.

\paragraph{A picture of the encoding.}
Think first of two stars. A row lets the first leaf subset vary,
a column lets the second vary. A crossing can compare the two bits.
The full leaf set, excluded from the grid itself, will later identify
the bit of a line even if that line meets many others.
\begin{center}
\small
\begin{tabular}{@{}c@{\quad}c@{\qquad}c@{}}
$\begin{array}{c|c}
\text{centre}&\text{leaves}\\\hline
3 & 7,\ 11\\
5 & 13,\ 17
\end{array}$ &
$\Longrightarrow$ &
$\begin{array}{c|ccc}
 & \varnothing & \{7\} & \{11\}\\\hline
 \varnothing & \boxed{z_1,z_2} & z_1 & z_1\\
 \{13\}      & z_2 & \cdot & \cdot\\
 \{17\}      & z_2 & \cdot & \cdot
\end{array}$
\end{tabular}

\smallskip
Two stars and their grid. The guard edge is omitted.
The test is at $(\varnothing,\varnothing)$.
\end{center}
\begin{lemma}[Line realization]\label{lem:line}
Assume the collection of lines is nonempty. Each test selects active lines through its grid point. The selected
lines at any one test have pairwise distinct roots. At the point of that test no other
active line through it has one of those selected roots.
Then there is a permutation target $B$ for which the quotient classes
are in bijection with the satisfying line assignments.
It suffices to process only the boxes in the proof, without enumerating
the entire grid.
\end{lemma}

For $k=2$ each direction has its own root and there is only one
line through a given point in each direction. Both conditions
are therefore automatic.

\begin{proof}
For a direction $j$ let $D_j$ consist of the other roots and, along the
path from $r(j)$ to $j$, the siblings of the successive path nodes below
the root. These are all internal nodes. The set
\[
                   W_j=D_j\cup L_j
\]
hits every path. A path either first diverges at an element of $D_j$
or ends at a leaf of $L_j$.
For $k=2$ this is the cover taking all but one centre and all the
leaves of the exceptional star, as in Damaschke and
Molokov~\cite[Theorem~12]{dm}.
For a line $\ell$ in direction $j$, let $U_\ell$ be the union of
its specified leaf subsets in all other bundles. Use the box
\[
             \mathcal B_\ell=\{U_\ell\cup V:V\subseteq W_j\}.
\]
Here we allow the full $L_j$ even though a grid point uses a proper
subset. The full bundle serves as a private coordinate of the line.
Let $\mathcal B$ be the union of the boxes.

\paragraph{The kernel on the boxes.}
For a node $v$ with prime $p_v$, put $D(v)=C_{p_v}-p_v C_1$.
For any set $S$ put $D(S)=\prod_{v\in S}D(v)$. We work with signed cycle sums, and allow rational coefficients
when constructing a target. On the layer without guard primes, the common
integer kernel of the path projections supported on $\mathcal B$ has basis
\[
           K_\ell=C_{p(U_\ell)}D(W_j).
\]
To see this, every path contains some $v\in W_j$ and
$C_{p_v} D(v)=0$. Thus $K_\ell$ is killed by that path.
Its coefficient at the \emph{top} $U_\ell\cup W_j$ of its box is one.
No other box contains that top. A different direction is missing
a leaf in $L_j$ and another line in direction $j$ has a different fixed part.

In fact the top is the only member of its box hitting every path.
Removing a leaf of $L_j$ misses its own path, whose internal nodes
are all unavailable. Removing $v\in D_j$ misses a path through $v$
to a missing leaf below it. Such a leaf exists because we used proper
subsets. No other available internal node lies on that path.

Now subtract the indicated multiples of $K_\ell$ from any common
kernel vector until all top coefficients vanish. If the remainder is
nonzero, take its largest nonzero period $t$. It misses a path of
length-product $a$, so $\gcd(a,t)=1$. Only periods divisible by $t$
can contribute to $C_{at}$ under multiplication by $C_a$.
By maximality only $t$ remains, with multiplier one, a contradiction.
This proves the assertion over the integers and the rationals. It is
the largest-period argument of~\cite[Lemma 2]{division}, applied to
overlapping paths instead of disjoint prime sets.

\paragraph{Reading several lines at once.}
Orient the line vector by
\[
             \widehat K_\ell=(-1)^{|W_j|+|U_\ell|}K_\ell .
\]
Its coefficient at $C_{p(S)}$ for $S\in\mathcal B_\ell$ is
\[
            (-1)^{|S|}\,p(W_j\setminus S).
\]
In particular the sign at a shared coordinate is independent of the
line. Write $X(z)=\sum_\ell z_\ell\widehat K_\ell$ for the signed
kernel vector. Initially give each $S\in\mathcal B$ the integer interval
between zero and $[C_{p(S)}]X(\mathbf1)$. At the private coordinate
$W_j\cup U_\ell$ this forces $0\le z_\ell\le1$.

At a test point $t$ let $R$ be all roots except the selected roots and
take $S=R\cup\bigcup_i t_i$. Its contributing lines are exactly the
selected ones. Indeed, the leaf part fixes the point off the varying
bundle, and $R\subseteq D_j$ holds precisely for directions whose roots
were selected. The hypothesis on extra lines gives the assertion.
After multiplying the coordinate by $(-1)^{|S|}$ the result is
$\sum_{\ell} w_\ell z_\ell$ with positive weights $w_\ell$.
For a pair impose the interval from the smaller to the larger weight.
For a triple impose the interval from the smallest weight to their sum.
These tests have precisely the desired Boolean meanings. None touches
a private coordinate. If several bounds are imposed on the same
coordinate use their intersection. The all-half array satisfies every
interval, including each intersection.

\paragraph{Putting intervals into the target.}
Let the final interval at $S$ be $[a_S,b_S]$ in the original sign.
Write $x_S(z)=[C_{p(S)}]X(z)$ and set
\[
 Y(z)=\sum_{S\in\mathcal B}
  \left((x_S(z)-a_S)C_{G p(S)}+G(b_S-x_S(z))C_{p(S)}\right),
 \qquad B=AY(\mathbf0).
\]
The guard kills changes within each pair, and every other anchor kills
$X(z)$ and its copy multiplied by $C_G$. Thus $AY(z)=B$ for every $z$.
The formula at zero gives integral coefficients. Evaluation at the
all-half array gives nonnegative coefficients. A private interval
of width one ensures nonemptiness.

Conversely every quotient period divides $G$ times the product of the
forest primes. A partial guard factor is impossible, since multiplying
by any path cycle would preserve that partial factor and $B$ has none.
The projection $C_aY$ of a quotient $Y$ is fixed for each anchor $C_a$.
Indeed,
the return counts $\phi_i(C_a)=a\,\mathbf1_{a\mid i}$ are multiplicative,
determine all cycle coefficients by triangular inversion, and
$\phi_i(A)>0$ whenever $a\mid i$ for an anchor $a$.
Hence $AZ=0$ implies $C_a Z=0$ for every anchor, also for signed $Z$.
This is the projection used in~\cite[Lemma~2, equation~(6)]{division}
and~\cite[Section~2]{two}. Applying this to the difference from $Y(\mathbf0)$ first gives, for
each $S$, the guard equation
\[
 y_{p(S)}+G y_{G p(S)}=G(b_S-a_S),
\]
with right side zero outside the boxes. There both entries vanish
by nonnegativity. The basis above describes the kernel on the boxes,
whereas signed solutions of the full equation can also have support
elsewhere. Thus
$x_S=y_{G p(S)}+a_S$ is integral and in its interval, with the other
entry forced. The path projections respect the two guard layers, so
$\sum_S x_S C_{p(S)}$ lies in the common kernel. Its unique coordinates
in the oriented basis are bits by the private bounds. This gives
the required inverse and proves parsimony.
\end{proof}

\paragraph{The state budget.}
For each $\ell$ in direction $j$, write $d_\ell=p(U_\ell)p(W_j)$.
Before imposing tests the total interval width weighted by the
ordinary periods is $\sum_\ell 2^{|W_j|}d_\ell$. Indeed every contribution
has that mass $d_\ell$ at each of its $2^{|W_j|}$ positions, and the
sign is common at each position. The final widths can only decrease.
It follows that
\begin{equation}\label{eq:size}
 |B|=|A|G\sum_{S\in\mathcal B}p(S)(b_S-a_S)
       \le |A|G\sum_{\ell}2^{|W_{j(\ell)}|} d_\ell .
\end{equation}
All $B$ periods divide $\lcm(\supp A)$.

\paragraph{Two lines.}
Return to the picture above. Use stars with centres $3,5$ and respective leaves $7,11$ and $13,17$.
Take $G=19\cdot23$. Then
$A=C_{21}+C_{33}+C_{65}+C_{85}+C_{437}$.
Activate only the two lines through the point with both subsets empty.
The oriented line vectors are
$-D(\{5,7,11\})$ and $-D(\{3,13,17\})$, identifying nodes with their
prime labels. The test at that point is
\[
             385\le385z_1+663z_2\le663.
\]
Only $(1,0)$ and $(0,1)$ survive. The initial weighted width is
$8(385+663)$ and the test reduces it by $770$.
Thus $|B|=641\cdot437\cdot7614=2\,132\,810\,838$.
The vector $(C_G-GC_1)D(3)D(5)$ is killed by $A$, but has a nonzero
entry at length $15$, outside both boxes. The two guard entries there
must both be zero in a quotient.

\section{Connecting occurrences without identifying distinct bits}
\label{sec:route}

We require one address space and a constant number of auxiliary coordinates.
An address $a$ is a $g$-letter word in an alphabet of size $u\ge2$.
The $g$ positions are grouped into blocks of at most $h$ positions,
one block per data tree. Each position has its own pool of $u$ leaves
in its tree, disjoint from the other pools. Select the leaf named by
the letter. The set at each bundle is required to remain proper,
including during changes. In our parameters $h$ is smaller than the
size of every bundle. To change one letter we first remove the old leaf,
then insert the new leaf, in two successive steps. Each step varies
a single bundle, even when the two leaves have different parents.
This explains the need for a line rather than a variable at each
grid point. One step will be read at both its endpoints.

\paragraph{Additional coordinates.}
Allocate a separate tree for each of the following seven coordinates.
Use one bundle in that tree, keep the others empty, and represent
values by distinct proper subsets of that bundle.
There are three flags $f_1,f_2,f_3$, two time coordinates, a lane and
a coordinate $H$ reserved for a line through each visited point.
The latter coordinate always has value zero at a point. More than one
value is available on its line. Each flag is zero or one.
The lane needs at most $1+u^h$ values, the two time coordinates
$O(g)$ each. We verify the available capacity below.

\paragraph{Tests.}
Use $m+6n$ addresses, enough for one test per clause and six sign tests
per variable. Pad a short nonempty clause to three literals by
repetition. In its test request the three literals on planes $1,2,3$.
For each variable $x$ and each ordered pair of distinct planes $(i,j)$,
request $x$ on plane $i$ and $\neg x$ on plane $j$.
A request on plane $i$ is a line in flag direction $f_i$ at that
address, with the other flags zero, both times zero, lane zero and
$H=0$. At the all-zero flag point use the three-line test for a clause
and the two-line test for a sign constraint. The other end of each
request has its flag set to one. This is the start of its route.
The six sign tests also represent variables absent from the clauses.

\paragraph{Enforcing equality.}
Use the following rule on each plane separately, keeping its one flag
set and the others zero. At each visited point $v$ activate its line
in direction $H$, carrying a bit $b_v$. A step from $v$ to $w$ changes
one bundle. Activate the line in that direction, and require its bit to
differ from $b_v$ at $v$ and from $b_w$ at $w$. Thus $b_v=b_w$, with
a unique extension to the step line. At each start require the request
bit to differ from $b_v$. This one reversal is the same at every start.

\paragraph{The routing permutation.}
On each plane choose a permutation of the used addresses whose cycles
are exactly the occurrences of each signed literal. Here an address
is used on that plane only if there is a request. Complete the permutation
by fixing unused addresses. We route the permutation, then join each
output back to the input at that same address. Thus there is one
equality component for each signed literal on a plane.

We recall the rearrangeable network argument used in~\cite[Lemma~5.2]{factor}.
Every permutation of $[u]^g$ factors into $2g-1$ permutations changing
one letter each. For $g=1$ this is immediate. Otherwise group inputs
and outputs by their last $g-1$ letters and draw one edge from each
input group to its prescribed output group per word. The resulting
$u$-regular bipartite multigraph has a perfect matching by Hall's
condition, by counting incident edges. Repeated removal partitions
it into $u$ perfect matchings. First change the first letter to
the matching index. Within each index route the induced bijection of
suffixes by induction. Finally set the first letter to the actual
output letter. All stages are permutations and can be found by
polynomially many augmenting-path operations. In the actual construction
only the paths of used inputs are activated, including their intermediate
addresses.

\paragraph{Scheduling the steps.}
A stage changing letter $i$ uses four successive time layers.
\begin{enumerate}
\item Move from lane zero to the lane encoding the entire current
block of letters containing $i$. Use a nonzero lane.
\item Remove the leaf of position $i$.
\item Insert the new leaf of position $i$.
\item Return to lane zero.
\end{enumerate}
The lane map is injective on the block at this stage. We perform both
data steps even for a letter left unchanged.
With $s=4(2g-1)-1$, number the layers $0,\ldots,s$. Layer $v$ has
time $(v,v)$. Between consecutive layers connect the output of one
to the input of the next by the two time steps
\[
             (v,v)\longrightarrow(v,v+1)\longrightarrow(v+1,v+1).
\]
The return from the last layer to the first, at each used output
address and lane zero, goes through $(s,0)$ as follows.
\[
                  (s,s)\longrightarrow(s,0)\longrightarrow(0,0).
\]
The output address set is the input address set. These are precisely
the required connections for the cycles of the routing permutation.

\begin{lemma}\label{lem:isolate}
The routing satisfies the isolation hypotheses of Lemma~\ref{lem:line}.
The number of active lines and visited points is $O((m+n)g)$.
Each satisfying assignment extends in exactly one way to the line
bits, and every satisfying line assignment arises in this manner.
\end{lemma}
\begin{proof}
Different planes have different fixed flags. At the all-zero flag
point there are only the requested flag lines. At a start only its
own request line can meet it among flag lines. Each $H$ line is
private to one point, because all visited points have $H=0$.

At a lane step the address is unique among the routed words, since
the stage inputs and outputs are distinct. At either data step,
the lane value together with the coordinates outside the selected
tree determines the entire stage input. Indeed all other blocks are unchanged, and
the lane identifies the original selected block. Consequently even
if the lines of two data steps would use different bundles of the
same tree, at a fixed data layer no other signal's line from that
tree meets either endpoint. At each time transfer the states of the
signals are distinct for the same reasons. In the indicated cyclic
time sequence, fixing one of the two time coordinates gives precisely
two time pairs, joined by the step changing the other coordinate.
Thus the same time line cannot join two signals. The only possible
meeting of several step lines at an endpoint uses different roots.
In particular, at one diagonal time a step starts and ends at
different points, and the incoming and outgoing time directions
use distinct trees. At a lane step the two endpoint sets have zero and
nonzero lane, respectively, in one order. At a data step they differ
by the presence of the leaf for the changed position. In particular
the two sets cannot meet even when the new letter equals the old one.
All incident conditions therefore satisfy
the hypotheses of Lemma~\ref{lem:line}. The counts of points and lines
follow from a constant number of steps per stage per request.

The equality components give one request value per signed literal
per plane. The sign constraints form $K_{3,3}$ minus the matching
between opposite signs on the same plane, a six-cycle. Hence every
positive copy has the same value and each negative copy the opposite.
The clause tests require precisely a satisfying truth assignment.
All line bits in each component are determined, so there is no
multiplicative factor in the count.
\end{proof}

\begin{corollary}[Certified multiples]\label{cor:multiples}
In this reduction one can supply quotients of $2B$ and $3B$ by $A$
whose sets of periods coincide and contain the support of every quotient
of $B$. The same strengthening applies to the pairwise coprime
construction of~\cite[Section 3]{division} after handling empty formulas
by preprocessing.
\end{corollary}
\begin{proof}
Set all active bits using any assignment to the variables and enforce
all copy and sign instructions, whether or not the clauses hold.
Call the resulting vector $x$. Both $z=\mathbf1/2$ and
$z'=(\mathbf1+x)/3$ satisfy every real interval. Indeed opposite bits
become complementary numbers strictly between zero and one. Their
weighted sum lies strictly between the two distinct weights. For
three bits every entry is at least $1/3$, so the sum is at least
the average weight and less than the sum of the weights. The average
strictly exceeds the minimum because a participating line's
weight contains a missing leaf of its own bundle, absent from the
other weights. All untested positive-width intervals are strict as
well by common sign. Thus $2Y(z)$ and $3Y(z')$ are integral, nonnegative,
and use exactly both layers of every positive-width interval.
All zero-width intervals have both layers zero, as required.
The coefficients are computable directly. Since $2$ and $3$ generate
every integer at least two by addition, the divisibility follows.

For the earlier construction on its actual grid apply the same substitution on active
sites only, leaving inactive sites at zero. Its sign and copy tests
use two distinct prime weights and the clauses use three distinct
prime weights. All other faces have the full interval. In the
two-layer formula of~\cite[Lemma 2]{division} the sign of a face
may swap its two slacks, which does not affect the argument.
Preprocessing here means using the replacements in
Section~\ref{sec:budget} before building the grid.
The assertion need not hold for arbitrary fixed exceptional instances.
\end{proof}

\section{How many states are needed?}\label{sec:budget}
Write $L=\lceil\log_2 T\rceil$, $W=\lceil\log_2(L+2)\rceil$ and take $h=W$.
Before routing, replace formulas containing an empty clause by two
opposite unit clauses on one variable, and variable-free true formulas
by one positive unit clause. This preserves the count. In the construction estimates $T,n,m$
now refer to the preprocessed formula. Its size is at most the original
size plus an absolute constant. We first treat any fixed $k\ge2$ and $\alpha=1$.
For the degree refinement let $k=2$ and fix a rational
$0<\alpha\le1$. The same parameters work in both cases.
In each tree every internal node has
\[
 b=\max\{2h+4,\lfloor L^\alpha/W^2\rfloor\}
 \quad\text{children},\qquad
 u=\left\lfloor b^{k-1}/h\right\rfloor
\]
where $u$ denotes the address alphabet size. Each tree has $b^{k-1}$
leaves and accommodates $h$ disjoint pools of $u$ leaves.
Take the least positive $g$ with $u^g\ge m+6n$, and use
$r=\lceil g/h\rceil+7$ trees, including the seven auxiliary trees.
For large $T$ each auxiliary bundle has enough proper subsets,
namely $2^b-1\ge\max\{1+u^h,4(2g-1),2\}$,
since $h\log u=O_k(W^2)=o(b)$ and $\log(g+1)=o(b)$.
For the finitely many smaller sizes increase $b$ until these tests
pass, recomputing $u,g$ accordingly. This terminates since the
number of subsets is exponential in $b$ while $u^h$ is polynomial
in $b$ at fixed $T,k$.
The integer parameters can be calculated by comparisons of powers
and bit lengths.

With $\beta=\alpha(k-1)$ we have
\[
 \log u=(\beta+o(1))\log L,\qquad
 g=(1/\beta+o(1))\frac{\log T}{\log L},\qquad
 r=O_{k,\alpha}(L/W^2).
\]
Choose consecutive odd primes. There are $O(rb^{k-1}+k)=L^{1+\beta+o(1)}$
primes, so the largest satisfies $p_*\le L^{1+\beta+o(1)}$
by the standard $j$th-prime estimate~\cite{rs}.
In particular $|A|$ and $G$ are polylogarithmic in $T$.
The boundary of a box has
\[
              |W_j|=r-1+(k-2)(b-1)+b=O_{k,\alpha}(L/W^2).
\]
In each ordinary data tree the selected data contain at most one
leaf per letter position, also during changes. The auxiliary
coordinates add at most $7b$ leaves. Consequently
\[
     d_\ell\le p_*^{g+7b+|W_j|}
        \le T^{1+1/\beta+o(1)},\qquad 2^{|W_j|}=T^{o(1)} .
\]
By Lemma~\ref{lem:isolate} and~\eqref{eq:size},
$N\le T^{2+1/\beta+o(1)}$. There are at least $m+6n$ distinct
request lines and private intervals of width one on every routed
instance, so $T=O(N)$ there. Thus for $k=2$ the maximum degree
$b$ is $O((\log N)^\alpha)$.

\paragraph{Unbounded $k$.}
For a single uniform construction approaching two, take instead
$\alpha=1$, $k=2+\lfloor\sqrt W\rfloor$ and $b=\max\{2h+4,\lfloor
L/W^3\rfloor\}$, with the same capacity adjustment for small sizes. Here $u^g<(m+6n)u\le6Tu$, $\log u=O(W^{3/2})$ and
$h\log u=o(b)$. We have $\log u\sim (k-1)\log L$ and
$g\sim \log T/((k-1)\log L)$. The prime count is at most
$O(r b^{k-1}+k)$, giving $\log p_*\le(k+o(k))\log L$.
Now
\[
 \log |A|=O(k^2\log L)=o(\log T),\quad
 |W_j|=O(r+kb),\quad
 (r+kb)\log p_*=o(\log T).
\]
The same calculation gives $d_\ell\le T^{1+o(1)}$ and
$N\le T^{2+o(1)}$. This is a uniform parameter choice in one
algorithm. Taking an infimum over a sequence of fixed-$k$
reductions would not suffice.

\paragraph{Encoding and empty cases.}
Assume the variables are declared explicitly and use the preprocessing
above. If $n>0$ and there are no clauses, the sign tests still give $2^n$
assignments. These conventions also handle unused variables.

The set of words has size $O(Tu)$, hence the routing is polynomial
in $T$. A sieve suffices to find the required primes in polynomial
time. Only the $O(Tg)$ boxes and their $2^{|W_j|}$ entries per box
are needed. Sorting merges coinciding ordinary lengths. Interval
tightening uses integer sums and comparisons. The absolute masses
of the signed terms in $Y(\mathbf0)$ are bounded by twice the
pre-test width sum times $G$, since every interval is inside the
original signed interval with endpoint zero. The same estimate
times $|A|$ applies to the signed product. Each length, coefficient
and partial sum therefore takes $O(\log T)$ bits, with constants
depending on the chosen fixed parameters. The lcm of all divisor
periods is never expanded. The final histograms can be written
as disjoint cycles with consecutive state labels in $O(N\log(2N))$
output bits.

Finally a canonical certificate lists one fixed-width nonnegative
multiplicity for each candidate period $1,\ldots,|B|$, checks the
mass and multiplies. There is exactly one accepting certificate per
quotient class. Use $\lceil\log_2(|B|+1)\rceil$ bits per multiplicity
in increasing order of length and require zero at unused lengths. The validity conditions on the input permutations
and graph can be checked in polynomial time by trial division.
Together with the standard parsimonious completeness of counting
3-CNF assignments~\cite[Section 3, Facts 1--2]{valiant}, this proves Theorem~\ref{th:main}
and the squarefree construction without further incidence restrictions,
as well as the two-prime degree refinement, in Theorem~\ref{th:size}.
Indeed one can encode a polynomial-time witness verifier by a Boolean
circuit of fan-in two and enforce each gate's entire truth table by
clauses of width at most three. For every accepting input there is
exactly one extension to the gate variables.

\section{Using prime powers to reduce the state cost}\label{sec:powers}

We now complete the bounded-rank constructions in Theorem~\ref{th:size}.
The first gain from powers occurs at $k=3$. A leaf still
identifies one anchor. The two primes above it can now distinguish
several bundles of leaves at the same parent. A bundle is still a
single coordinate of the grid.

\subsection{Two thresholds and one leaf}

Say that $s$ \emph{hits} $a$ if $1\le v_p(s)\le v_p(a)$ for some
prime $p$. Thus at least one entire nontrivial prime power of $s$ must divide $a$.
Take a root prime $p$, its $b$ children with primes $q$, and for each
child $b$ bundles indexed by $t=1,\ldots,b$. Each bundle has $b$
fresh leaf primes $\lambda$. Its anchors are
\[
                       p^t q^{b+1-t}\lambda .
\]
To single out bundle $t$, use $p^{t+1}$ if $t<b$ and $q^{b+2-t}$
if $t>1$. The first factor hits all higher indices at this child,
the second all lower ones. Neither hits index $t$, where we must
supply the leaves themselves. For $b=3$ and $t=2$, one representative
leaf per bundle gives
\[
\begin{array}{c|ccc}
\text{anchor} & p q^3\lambda_1 & p^2q^2\lambda_2 & p^3q\lambda_3\\ \hline
\text{factor used} & q^3 & \lambda_2 & p^3 .
\end{array}
\]
Opposite thresholds also occur in the choice construction of
Angel et al.~\cite[proof of Theorem~2, Fig.~1]{dpvc}.
The point for division is that we can route through $b^3$ leaves
per root and still isolate the coefficient of each line.

\subsection{Bundles indexed by tuples}

Fix $k\ge3$. Use $r$ trees, each with $k-1$ internal vertices
on every root-to-leaf path. Each root has $b$ internal children.
Subsequent internal branching has $d$ children until the last
internal level. At each last parent, put a bundle of $d$ leaves
for every tuple
\[
  \mathbf t=(t_1,\ldots,t_{k-1}),\qquad t_j\ge1,\qquad
                   \sum_j t_j=e+k-2 ,
\]
where $e\ge1$. Thus every $t_j\le e$. A direction is a parent
together with a tuple. Assign distinct odd primes to all vertices.
For a path with internal primes $p_1,\ldots,p_{k-1}$, the ordinary
anchor of a leaf $\lambda$ in bundle $\mathbf t$ is
\[
                         \lambda\prod_j p_j^{t_j}.
\]
Take one cycle per anchor and one guard cycle whose length $G$ is
the product of $k$ new distinct odd primes. All anchors have exactly
$k$ distinct prime factors. The number of leaves per tree is
\begin{equation}\label{eq:bundlecount}
              M=b d^{k-2}\binom{e+k-3}{k-2}.
\end{equation}
Indeed there are $bd^{k-3}$ last parents and the binomial counts
the weak compositions of $e-1$ into $k-1$ parts.

\paragraph{The box of a line.}
As in Lemma~\ref{lem:line}, a point chooses a proper subset of each
bundle and a line $\ell$ varies just one bundle. Write $U_\ell$
for the product of its fixed leaves. For the varying bundle let
$W_\ell$ consist of three kinds of factors.
\begin{itemize}
\item the other roots and the siblings of the nonroot internal
vertices on its path, all to exponent one,
\item all its own leaf primes,
\item $p_j^{t_j+1}$ for every $j$ with $t_j<e$.
\end{itemize}
These factors are pairwise coprime and coprime to $U_\ell$.
A power is included in full or omitted. Put
\[
 \mathcal B_\ell=\left\{U_\ell\prod_{w\in V} w: V\subseteq W_\ell\right\},
       \qquad d_\ell=U_\ell\prod_{w\in W_\ell}w .
\]
All these periods divide the divisor lcm, since each internal
vertex occurs at exponent $e$ in some tuple.

\paragraph{Why the top is private.}
Every ordinary anchor is divisible by some $w\in W_\ell$.
A different internal path first diverges at another root or a
sibling. On the same path a different tuple increases some entry
because the sum is fixed. The line's own bundle uses its leaves.

Conversely, removing any $w\in W_\ell$ from $d_\ell$ loses a hit.
For a leaf in the varying bundle take its anchor. For a sibling or another root
continue down that branch with the same tuple and take a leaf
missing from its fixed subset. All thresholds on the common prefix
are too high. For a threshold at $j$, increase $t_j$ by one and
decrease another entry greater than one. Such an entry exists
because $t_j<e$. Take a missing leaf in this new bundle. Only the
removed factor could hit the resulting anchor. Further deletions
cannot restore a hit, since they remove whole prime powers.
Hence $d_\ell$ alone among the members of its box hits every
ordinary anchor. No other box contains $d_\ell$. A different
direction misses a leaf in the varying bundle and a distinct
parallel line has different fixed leaves.

\subsection{What changes in the line proof}

On the layer without guard factors, use the signed cycle sum
\[
                K_\ell=C_{U_\ell}\prod_{w\in W_\ell}(C_w-wC_1).
\]
Each ordinary projection kills it by divisibility. The top
coefficient is one. To prove completeness on the union of the
active boxes, subtract the top multiples of these vectors from a
common kernel vector supported there. If a nonzero entry remains,
let $s$ be its largest period. All top coefficients are now zero.
Thus $s$ misses some ordinary anchor $a$. For each $p\mid s$,
$v_p(s)>v_p(a)$, so
\[
              \lcm(a,t)=\lcm(a,s)\quad\Longrightarrow\quad s\mid t .
\]
Only the term at $s$ can survive in this row. Its multiplier
$\gcd(a,s)$ can exceed one but cannot vanish. This contradiction
proves completeness, and the unit top coefficients give an
integer basis.

Orient $K_\ell$ by $(-1)^{\omega(d_\ell)}$. Its coefficient at
$s\in\mathcal B_\ell$ is $(-1)^{\omega(s)}d_\ell/s$, since each
omitted factor removes one distinct prime. At a test point multiply
the chosen leaves by the unselected roots to exponent one.
The root of a line's own tree occurs in its box only to exponent
zero or at least two. Thus lines with unselected roots cannot
contribute. For selected roots the leaf part tests incidence with
the point, and Lemma~\ref{lem:isolate} excludes extra lines.
In particular, each participating weight contains a missing leaf
of its own bundle absent from every other weight. The intervals
of Lemma~\ref{lem:line} and the strict inequalities in
Corollary~\ref{cor:multiples} therefore apply unchanged.

For clarity, let $x_s(z)$ be the sum of the oriented coefficients
times their line variables, and $[a_s,b_s]$ the final interval.
The two terms in $Y(z)$ are now
\[
        (x_s(z)-a_s)C_{Gs}+G(b_s-x_s(z))C_s .
\]
Again $B=AY(\mathbf0)=AY(\mathbf1/2)$ is integral, nonnegative
and nonempty. Every quotient period divides the divisor lcm by
positivity, and a partial guard would persist under an ordinary
anchor. The individual guard projection imposes
$y_s+G y_{Gs}=G(b_s-a_s)$ at every guard-free divisor of the lcm,
with zero right side off the boxes. Nonnegativity thus eliminates
all missing intermediate powers as well. On the boxes the integers
$y_{Gs}+a_s$ lie in their intervals and form a common kernel vector
by comparison with $Y(\mathbf0)$ on the full guard layer.
The private tops recover exactly the line bits. This proves the
bijection for the new directions.

\subsection{Meeting the three bounds simultaneously}

For $0<\delta\le1$ start with Theorem~\ref{th:main} with
$\alpha=\delta$. Every pair of primes occurs together in at most
one support and the anchors are squarefree. Suppose now that
$\delta>1$. We want about $b^\delta$ leaves per root. First grow
the branching factor $d$ up to $b$, then use the tuple parameter
$e$ to supply any remaining growth. Specifically, take
\[
  x=\min\{1,(\delta-1)/(k-2)\},\qquad
  y=(\delta-1)/(k-2)-x,\qquad
  d=\lfloor b^x\rfloor,\quad e=\lfloor b^y\rfloor .
\]
Then $0<x\le1$, $0\le y\le\rho$ and
$M=\Theta_k(b^\delta)$ by~\eqref{eq:bundlecount}.
Each ordinary support contains a unique leaf. Thus $\Delta=M$,
attained at the root, and $\mu=M/b$, attained at a root and a
child. Indeed any pair in a tree includes at least one nonroot
vertex and is confined to its branch below the root. The maximum
exponent is $e$, so for $\delta\le k-1$ all periods are squarefree.

Use the preprocessing, $L=\lceil\log_2 T\rceil$ and
$h=\lceil\log_2(L+2)\rceil$ of Section~\ref{sec:budget}. Start at
$b=\max\{2,\lfloor L/h^2\rfloor\}$. For each trial recompute
$d,e,M$ and $u=\lfloor M/h\rfloor$. If $u<2$ or $d\le h$,
increase $b$ and restart. Otherwise take the least $g\ge1$
with $u^g\ge m+6n$. Increase $b$ and restart if
\[
                2^d-1<\max\{1+u^h,4(2g-1),2\}.
\]
Once the tests pass put $r=\lceil g/h\rceil+7$.
For fixed $T$, $g$ stays bounded as $b$ grows and $2^d$ eventually
dominates every polynomial in $b$. For all sufficiently large $T$
the initial choice works, since $h\log u+\log(g+1)=O_k(h^2)=o(d)$.
Rational powers are rounded by integer comparisons.

Allocate disjoint pools of $u$ leaves for up to $h$ positions in
each data tree. At most $h<d$ leaves are selected there, including
during a change. Use one bundle per auxiliary tree. The routing
of Section~\ref{sec:route} still changes one bundle per data step.
In the isolation proof, all other data trees and the lane determine
the entire stage input. This argument uses no distinction between
parents of bundles, so it remains valid when a parent has several
tuples. We obtain $O(Tg)$ active lines with the same unique
extensions. The distinct request lines have private intervals
of width one, hence $T=O(N)$ after preprocessing. Since
$\delta\le a$ and $\delta-1\le c$ whenever the corresponding
conditions are imposed, the promised bounds on $\Delta,\mu,E$
follow.

As $\log u=(\delta+o(1))\log L$, we have
\[
     g=(1/\delta+o(1))\frac{\log T}{\log L},\qquad
     r=O_{k,\delta}(L/h^2).
\]
Using consecutive odd primes for $O_k(rM+k)$ vertices gives a
largest prime $p_*\le L^{1+\delta+o(1)}$ by~\cite{rs}.
An ordinary anchor has exponent sum $e+k-1$, so $|A|G=T^{o(1)}$.
Each line fixes at most $g+7d$ leaves. Its other factors have
total exponent $O_k(r+b+d+e)=O_{k,\delta}(L/h^2)$, giving
\[
          d_\ell\le p_*^{g+O_{k,\delta}(L/h^2)}
                       \le T^{1+1/\delta+o(1)} .
\]
Every box entry contributes $d_\ell$ to the initial weighted
width for its line. As in~\eqref{eq:size},
\[
      |B|\le |A|G\sum_\ell 2^{|W_\ell|}d_\ell
                    \le T^{2+1/\delta+o(1)} .
\]
The same sum bounds the absolute masses of signed intermediate
terms up to a constant. With $O_{k,\delta}(\log T)$ bits per
integer and $O(Tu)$ words to route, construction and explicit
output take polynomial bit time. In particular for $k=3$ without
further restrictions, $d=e=b$, $\delta=3$ and the state exponent
is $7/3$.

\paragraph{Padding to exactly $k$ primes when $0<\delta\le1$.}
If $k>2$, give each edge $a$ of the two-prime construction,
including the guard, a private product $d_a$ of $k-2$ fresh odd
primes, all disjoint. With the signed reference $Y^0=Y(\mathbf0)$
and the nonnegative rational $Y^*=Y(\mathbf1/2)$, put
\[
             A'=\sum_a C_{a d_a},\qquad B'=A'Y^0=A'Y^* .
\]
The equality follows from the individual projections, so $B'$ is a
nonempty integral target even for a false formula. Each target
period carries the tag of exactly one edge. If a quotient used a
fresh prime, some different edge would produce a forbidden period
with primes from two tags. On histograms free of tags, multiplication
by $C_{d_a}$ simply multiplies each length by $d_a$ injectively.
Thus the individual new projections give exactly the old equations,
and the converse holds as well. A second edge is essential to this
argument. For one edge, $C_{105}(C_7+8C_1)=15C_{105}$ whereas
$C_{15}(C_7+8C_1)\ne15C_{15}$.
There are only polylogarithmically many tags of polylogarithmic
size for fixed $k$. The state cost increases by at most their
maximum, $\Delta$ is unchanged and $\mu=1$.

\section{Bounding the number of choices in one independent part}
\label{sec:upper}

For decision it is enough to find a quotient. The obstruction to small
count-preserving reductions uses the prime factors of the answer.
A large number of independent choices can make the answer itself
much larger than any of its prime factors.

\subsection{Which coordinates are invisible?}

Check $b_0=|B|/|A|$ is a positive integer. All quotient periods are then
at most $b_0$. On that full domain put
\[
       z_s(X)=\sum_{s\mid t}\frac{t}{s}x_t,\qquad 1\le s\le b_0 .
\]
This change of integer coordinates is triangular with diagonal one.
For any anchor $C_a$ and any $v$, let $s$ be the product of those
full prime powers $p^i\Vert v$ with $i>v_p(a)$. Then
\begin{equation}\label{eq:z}
              z_v(C_a X)=\frac{as}{v}z_s(X),
\end{equation}
where $z_s=0$ beyond the domain. Indeed $v\mid\lcm(a,t)$ if and only
if $s\mid t$, and the product mass contributed by $C_t$ is $at$.

Call $s$ \emph{free} if, for every divisor period $a$, some prime $p$
satisfies $1\le v_p(s)\le v_p(a)$. These are exactly the coordinates
unconstrained by the linear product equality, before requiring
nonnegativity. In fact each other $s$ occurs in~\eqref{eq:z}
for some $a$ by taking $v=\lcm(a,s)$. No free $s$ occurs.
The common-kernel property of the anchor projections then proves
the characterization. Solve $AX=B$ over the rationals on the full
domain first, rejecting inconsistency. This gives all the fixed values
of $z_s$, which must be integral. Every choice of integer values at
the free coordinates gives an integral vector by inversion, still
subject to nonnegativity in the original coordinates.

\paragraph{Separating the outside factors.}
Suppose freedom of $s$ depends only on the part supported on a set
$U$ of primes. Write $s=rd$ where every prime in $d$ belongs to $U$
and no prime in $r$ does. For each such $r$, put
\[
 z^r_d=\sum_{d\mid e}(e/d)x_{re},\qquad
 z_{rd}=\sum_{r\mid r'}(r'/r)z^{r'}_d .
\]
Here $e$ uses only primes in $U$, $r'$ only primes outside $U$,
and all indices obey the numerical cutoff. For each fixed $d$ the
second formula can be inverted downwards on the outside factors,
since either all its coordinates are fixed or all are free.
Thus the ordinary variables $x_{re}$ split into independent blocks
indexed by $r$. Their nonnegativity is local. The mass
$r z^r_1$ is fixed, since $1$ is never free. Reject negative block
mass. The block masses sum to $b_0$. The total answer is the product
of the block answers. For instance, choosing an inside value at $r=1$
can impose no further condition on the variables at $r=3$ if 3 is
outside $U$. The inversion has already accounted for the multiples
shared by the two original sums. A block with zero mass has at most the zero
solution, which must also pass its fixed equations.

If a fixed point occurs in $A$, there are no free coordinates.
If every anchor is prime and there is no fixed point, take
$U$ to consist of those primes. The only possible free $d$ is
$\prod_{p\in U}p$. Within each block every ordinary coefficient is
therefore an integral affine function of one integer, or fixed.
Intersect the nonnegativity inequalities and the mass bound
$0\le z^r_d\le z^r_1/d$ to get an integer interval. This gives
polynomial decision, construction and exact counting on explicit
prime-period inputs.

\subsection{Which primes can matter?}
\label{sec:relevant}

Write $K=\lfloor\log_2 b_0\rfloor$. An index $s\le b_0$ uses at
most $K$ distinct primes, each at a level $i_p=v_p(s)\le K$.
For the next lemma we drop the product bound and impose just these
two restrictions. A \emph{labelled support} $H$ assigns a positive
integer $e_H(p)$ to each $p\in H$. An index hits $H$ if
\[
                  1\le i_p\le e_H(p)\quad\text{for some }p\in H .
\]
Deleting a prime sets its level to zero. Retaining a prime leaves
its level unchanged. The labels of an anchor are its prime exponents,
so a free index hits all the labelled supports.

We seek a single set $U$ that works for \emph{all} indices.
Equivalently it must contain the union of the supports of all
hits of the entire family that are minimal under deletion of primes.
Indeed, any hit can be pruned to such a minimal hit, and restoring
deleted primes at their original levels preserves every hit.
In the squarefree case only level one can help, giving the familiar
union of small minimal hitting sets~\cite[Theorem~16]{dm}.

\begin{lemma}[Retaining relevant primes]\label{lem:cover}
Let the supports have size at most $k\ge2$ and labels at most $E$.
Count distinct underlying supports when defining the maximum number
$\Delta$ containing one prime and the maximum number $\mu$ containing
a specified pair of distinct primes. For $K\ge1$ a set $U$ as above
can be computed with size bounded simultaneously by
\begin{align*}
 &kK\bigl(1+(k-1)\Delta\bigr),\\
 &kK\bigl(1+(k-1)K\mu\bigr),\\
 &O_k\bigl(K^k(1+\min\{E,K\})^{k-2}\bigr).
\end{align*}
The running time is polynomial in the labelled input size and $K$
for fixed $k$.
\end{lemma}
\begin{proof}
An empty family, an empty support or $K=0$ requires no retained
primes. In the remaining cases greedily construct an inclusion-maximal
collection of pairwise disjoint supports. If it has more than $K$
members, there is no hit of the family and we can return the empty
set. Otherwise its union $D$ has size at most $kK$ and meets every
support by maximality. We keep $D$ in each of three constructions
and return the smallest resulting set. Adding all primes sharing a
support with some $p\in D$ gives the first bound.

For $p\in D$ and $0\le i\le K$, let $\mathcal F_{p,i}$ consist of the
supports containing $p$ that it misses at level $i$, with $p$ removed
and all other labels retained. In particular $\mathcal F_{p,0}$ uses
all supports containing $p$. As $i$ runs through
\[
                      1,2,\ldots,K,0
\]
the residual families are nested by inclusion. If an index hits the
family, its other primes must hit the entire residual family at the
actual level $i_p$.

For the second bound discard from this list each family with an
empty support or more than $K\mu$ distinct underlying supports.
Neither is possible at the actual level of a successful index.
Indeed each other prime lies together with $p$ in at most $\mu$
underlying supports. For each $p$ add all primes of the largest
remaining family, if there is one. This costs at most $(k-1)K\mu$
primes per $p$. It preserves every hit, since each support meets
$D$ and any part missed by a chosen $p\in D$ in that support is
handled by the corresponding retained family.

For the third bound we proceed by induction on the maximum support
size $j$. For $j=1$ keep the at most $K$ primes in $D$. For $j=2$
we have $\mu\le1$, so the second argument gives $2K(1+K)$.
This is the step that saves one factor of the number of levels.
For $j\ge3$ compute a retaining set recursively for every distinct
$\mathcal F_{p,i}$ at each $p\in D$ and add all these sets to $D$.
To check the induction, take a successful index and any support $H$.
Choose $p\in D\cap H$. If $p$ hits $H$, it still does so after
truncation. Otherwise $H\setminus\{p\}$ belongs to
$\mathcal F_{p,i_p}$, hit by the other primes of the index. The
induction hypothesis preserves this hit. The converse follows by
restoring the deleted primes.

The family at level one is empty, and all levels above $E$ give
the family at zero. Thus at most $1+\min\{E,K\}$ distinct families
occur per $p$. If $f_j$ bounds the size at rank $j$, we can take
\[
 f_2=2K(1+K),\qquad
 f_j=jK\bigl(1+(1+\min\{E,K\})f_{j-1}\bigr)\quad(j\ge3).
\]
This proves the last bound. The recursion has depth at most $k$
and branching at most $kK(K+1)$. Each node uses only polynomial
work on subfamilies of the original input.
\end{proof}

Labels must survive the recursion even when supports coincide.
For anchors $3\cdot5^2\cdot7^2$, $3^2$ and $3^2\cdot5\cdot7$,
the index $45$ is free and $9$ is not. Merging the first and last
anchors by taking coordinatewise maxima would incorrectly accept $9$.

For two-element supports the substitution $i_p\mapsto K+1-i_p$
at positive levels, leaving zero unchanged, converts each hit into
a threshold test with demand $K+1-\min\{K,e_H(p)\}$. This is the
local covering condition of Directed Power Vertex Cover. Its
quadratic decision kernel~\cite[Theorem~10]{dpvc} is a useful
comparison for the rank-two step. Here we retain the truth value
for every bounded index simultaneously. The next construction shows why higher ranks can require extra
factors of the number of levels.

\subsection{Sharpness of the labelled bound}\label{par:unionsharp}
Return to the construction of Section~\ref{sec:powers} for $k\ge3$.
We now show that Lemma~\ref{lem:cover} is sharp up to factors
depending only on $k$. Consider indices with at most
$K$ prime bases and each exponent at most $K$, without a bound on
their product. For $K\ge2k$ and $E\ge1$ omit the guard and take
$r=b=d=\lfloor K/k\rfloor$ and $e=\min\{E,b\}$.
For each bundle set $U_\ell=1$. The product of $W_\ell$ has at most
\[
                 (b-1)+(k-2)(b-1)+b+(k-1)=kb
\]
bases and all its exponents are at most $K$. It hits every anchor,
but deleting any base at fixed remaining exponents destroys a hit,
as proved above. Every leaf therefore belongs to such a minimal
support and must be retained by any common set of bases preserving
all these hits by restriction. The leaves alone number
\[
       rM=\Theta_k\bigl(K^k(1+\min\{E,K\})^{k-2}\bigr).
\]
We can also impose both incidence caps simultaneously. Given positive integer caps $D$ on $\Delta$ and $J$ on
$\mu$, retain just $\min\{D,bJ,M\}$ leaves in each tree, with at
most $J$ in each of the $b$ branches below its root. This is possible
since each branch has $M/b$ leaves. Keep only the corresponding
anchors. Each surviving leaf is still indispensable in its former
product of $W_\ell$. This product hits the smaller family, and only
the leaf hits its own anchor. Primes no longer occurring in the
pruned family may first be dropped from the witness. Minimizing this witness by deleting primes must preserve
the leaf. Since any pair lies in at most one branch, the two
caps hold and the number of required bases is
\[
  \Omega_k\!\left(\min\{KD,\ K^2J,\ K^k(1+\min\{E,K\})^{k-2}\}\right).
\]
For $k=2$ set $b=\lfloor K/2\rfloor$ and take $b$ stars with
$\min\{D,b\}$ leaves each, using all leaves of one star and the other
roots to hit the family. This is the disjoint-star construction
of~\cite[Theorem~12]{dm} with the leaf count capped at $D$.
These sharpness statements concern the abstract support and level
budgets. The numerical size bound on a quotient index is a separate
constraint.

\subsection{From relevant primes to a bound on each block}

\paragraph{Computing the relevant primes from the tables.}
In an explicit instance we only need indices up to $b_0$.
Mark every free $s\le b_0$. Among the marked indices keep those for
which $s/p^{v_p(s)}$ is unmarked for every prime $p\mid s$.
We remove the \emph{whole} prime power so that all retained levels
stay unchanged. Let $U$ be the union of the prime supports of the
indices kept.

Every free index can be reduced to a kept one by successive deletions,
all within the cutoff. Restoring the other primes from $U$ preserves
every hit. A nonfree index cannot become free by deletion. Thus the
restriction to $U$ determines freedom. Each kept index is also
deletion-minimal in the abstract model of Lemma~\ref{lem:cover},
since all its deletions already lie below the numerical cutoff.
Consequently this $U$ is contained in every set retained by the lemma.
The scan takes polynomial bit time by trial division since $b_0\le N$,
even when $k(A)$ grows. This argument uses explicit tables. On binary
lists the cutoff can be exponential in the input length.

\paragraph{Counting possible periods.}
With the degree, pair and power bounds of Theorem~\ref{th:size},
Lemma~\ref{lem:cover} gives
\[
                         |U|\le(\log N)^{1+\delta+o(1)}.
\]
Indeed $K=O(\log N)$, and the three bounds have exponents
$1+a$, $2+c$ and $k+(k-2)\rho$, respectively, whenever the
corresponding promises are imposed. Without a power promise
$E\le\log_2 N$ suffices. For $k=2$ the last exponent is always two.

Let $\Psi_U(y)$ count positive integers at most $y$ supported on
$U$. For any fixed $\delta/(1+\delta)<\sigma<1$, Rankin's trick~\cite{rankin}
of weighting each such $d$ by $(y/d)^\sigma\ge1$ gives
\[
 \Psi_U(y)\le y^\sigma\prod_{p\in U}(1-p^{-\sigma})^{-1}
             \le y^\sigma N^{o(1)} .
\]
The logarithm of the product is $O_\sigma(\sum_{p\in U}p^{-\sigma})$,
at most $O_\sigma((1+|U|)^{1-\sigma})=o(\log N)$ by ordering the primes.
In a block with outside factor $r$, at most $\Psi_U(y)$ nonzero
coefficients $x_{rd}$ have $d\le y$. Each larger one costs more
than $y$ states, so there are at most $N/y$ of them. Taking
$y=N^{1/(1+\sigma)}$ gives a support bound
$N^{\sigma/(1+\sigma)+o(1)}$. As this holds for every fixed
$\sigma$ above the threshold, the bound is
\[
              N^{\theta+o(1)},\qquad \theta=\frac{\delta}{1+2\delta}.
\]
This includes $\delta=0$.

Enumerate the positive entries of each block in increasing order
of period. At a node choose the next period and its multiplicity
within the remaining mass, with at most $N^2$ choices. Test all
fixed equations when the mass is exhausted. This visits each valid
histogram once. The support bound applies to partial choices as
well, giving at most $2^{N^{\theta+o(1)}}$ nodes per block.
Multiply the block counts and concatenate one witness per nonempty
block if all are feasible. There are at most $N$ blocks. A prime
dividing a positive product divides some block count, so it too is
at most $2^{N^{\theta+o(1)}}$. This use of prime divisors follows
the obstruction in~\cite[Appendix~B]{rank}.

All prime factorizations here can use trial division. The rational
system has polynomial dimensions since $at\le |A|b_0=|B|$.
Determinant bounds give polynomial bit cost for exact elimination
and the triangular inversions. Even $(N+1)^N$ possible histograms
require only $O(N\log(2N))$ bits for their count. A depth-first
search stores one branch and polynomially many counters. The scan
above avoids running the recursion of Lemma~\ref{lem:cover}. The
polynomial overhead has absolute exponent. The algorithm needs none
of the promise rates, the choice of $\sigma$ or the error terms.
Without restrictions, even a single block has search depth
$O(\sqrt N)$, since $s$ distinct periods cost at least $s(s+1)/2$
states.

\section{A size obstruction independent of time hypotheses}\label{sec:obstruction}

For every sufficiently large integer $j$ choose a $j$-bit prime $P$,
which exists by Bertrand's postulate. A Boolean comparison $x<P$
on $j$ bits uses $O(j)$ gates of fan-in at most two, by keeping
prefix equality and strict comparison. Encode each gate by the
clauses of its truth table and force the output to be true. The
resulting 3-CNF has $T=O(j)$ with precisely $P$ assignments,
since gate variables extend the input uniquely. Existence of these
formulas suffices. No uniform prime construction is required.

For every count-scaling map in Theorem~\ref{th:size}, the prime $P$ divides a
positive target count. If the bound on prime divisors is
$2^{N^{\theta+o(1)}}$, then $j-1\le N^{\theta+o(1)}$.
Choose $j$ proportional to the source size budget, with a sufficiently
small absolute proportionality constant. For $\theta>0$ this gives
the stated worst-case exponent $1/\theta$. For $\theta=0$ the lower
bound exceeds every fixed polynomial eventually. With no restrictions,
the crude support estimate gives $\theta=1/2$. This completes the
size proof. Standard binary variable names and successor labels add
at most logarithmic factors and do not change the stated exponents.

\paragraph{What is sharp.}
For the parsimonious constructions just proved, the prime-valued
source formulas attain the prime-factor exponent. Indeed $N\le T^{1/\theta+o(1)}$ for $\theta>0$ and
$\log P=\Theta(T)$, so $\log P\ge N^{\theta-o(1)}$.
A single block on such an instance must have at least $P$ solutions. This proves sharpness
for algorithms listing the solutions of each such block individually. It does not show
that a faster decision or exact counting algorithm is impossible.

\paragraph{Fixed affine changes of the answer.}
The same state lower bound applies if, for every sufficiently large
model count $M$, the positive target count is a multiple of $aM+c$
for fixed integers $a>0$ and $c$. For a sufficiently large $j$-bit
prime $p$ we have $p\nmid a$, so choose $p\le M<2p$ with $aM\equiv-c\pmod p$.
The comparator for $M$ still uses $O(j)$ gates, and $p$ divides the
positive answer. The argument even works if $aM+c$ divides a product
of positive answers, since some individual answer must have $p$ as a
prime divisor. In this case the bound concerns the largest instance.
It imposes no such conclusion on arbitrary postprocessing.

\section{How the exponents transfer to running time}\label{sec:transfer}

The enumeration argument bounds the support of any \emph{one}
solution. To use a Boolean solver we need something stronger.
Before seeing the solution we must choose a short list that contains
the supports of \emph{all} solutions in a block. One projected
histogram supplies such a list.

\begin{lemma}[One list per block]\label{lem:projectionlist}
In polynomial time one can either reject correctly or construct,
for each outside factor $r$, a set $C_r$ of inside indices containing
every $e$ for which $x_{re}>0$ in some quotient. For any one fixed
anchor with its factors outside $U$ erased, write $a$ for the
remaining integer and $\tau(a)$ for its number of divisors. With
$m_r=z^r_1$ one can ensure
\[
                   \sum_{e\in C_r} e\le\tau(a)m_r .
\]
\end{lemma}
\begin{proof}
Use the numerical scan in Section~\ref{sec:upper} to choose $U$,
also in the unrestricted case. Set all free coordinates to zero and
invert to obtain a signed
integral reference. For the local histogram $X_r=\sum_e x_{re}C_e$
the projection $C_aX_r$ is fixed. Indeed any inside index missing
$a$ misses the original anchor too, so~\eqref{eq:z} expresses all
the projected coordinates in prescribed local values. We use the
shortened anchor only on this block.

Write the projection of the reference as $\sum_w M_w C_{aw}$ and
reject negative coefficients. By mass, $\sum_w w M_w=m_r$.
Each $e$ contributes to one row, $w=e/h$ with $h=\gcd(a,e)$,
and consumes $h$ copies there per cycle. Scan all inside indices
$e\le b_0/r$ and retain those with $h\le M_{e/h}$, taking missing
rows as zero. For each $w$ there are at most $\tau(a)$ choices of
$h\mid a$ and $e=hw\le M_w w$. Summing proves the claim.
\end{proof}

For example, $A=C_2$ and $B=2C_2+2C_6$ give $b_0=8$. With $U=\{2\}$
the positive blocks are $r=1,3$, each with $m_r=2$ and $C_r=\{1,2\}$.
The equation in each block is $x_r+2x_{2r}=2$. The total count is
$2\cdot2=4$.

\begin{lemma}[Product of short formulas]\label{lem:formulas}
In polynomial bit time we can produce 3-CNF formulas $F_r$ such
that quotient classes correspond bijectively to tuples of their
models. The correspondence is computable in both directions in
polynomial time. Each formula has at most $N^{\theta+o(1)}$ bits
in the setting of Theorem~\ref{th:size}, and their total length
is $O(\sqrt N\log^4(2N))$ bits.
\end{lemma}
\begin{proof}
For fixed bounds on the multiplicity threshold and on the number
of heavy rows per projection, \cite[Proposition~B.1]{rank} separates
independent factors from a single short formula. Here we retain one
formula per block, without either bound.

A rejection gives one contradictory formula. Check zero blocks
directly. In each remaining block let $D_r$ be the divisor closure
of $C_r$. Check that all prescribed $d z^r_d$ are in $[0,m_r]$
and that prescribed entries outside $D_r$ vanish. Give each
$e\in C_r$ a fixed-width binary field in $[0,b_0]$, using a circuit
to reject out-of-range values. All other variables are zero.
We must check the prescribed sums without making a dense matrix.

Initialize $H_e=e x_{re}$ on $D_r$. For each prime $p$ in increasing
order, visit in decreasing order all $e$ with $ep\in D_r$ and set
$H_e\gets H_e+H_{ep}$. After this pass the sums include every
power of $p$ as well as products of previously processed primes.
Divisor closure ensures that no intermediate index is missing.
Thus $H_d=d z^r_d$ at the end. This is the zeta transform on
reverse divisibility~\cite[Algorithm~3 and Proposition~4]{zeta}.
In each interval the unique increasing path divides out the
prime factors of the ratio in sorted order.
Compare with every prescribed value, including the mass.

There are at most $|D_r|\log_2 N$ additions, one per distinct
prime divisor of each index. All sums use $O(\log N)$ bits even
on invalid codes, since at most $N$ terms of polynomial magnitude
occur. Constant multiplications, additions and checks together use
$O(|D_r|\log^2(2N))$ Boolean gates. Encode every gate of fan-in at
most two by equivalence clauses and assert the output. Each valid
tuple of fields extends uniquely. Variable names cost $O(\log N)$ bits.
This gives the bijection, since the nonnegative histograms satisfying
the prescribed values are exactly the solutions.

Since $\sum_{d\mid e}d\le e(1+\log e)$, Lemma~\ref{lem:projectionlist}
gives $\sum_{d\in D_r}d\le(1+\log b_0)\tau(a)m_r$. The integers
$rd$ across these closures are distinct, and
\[
 \sum_r\sum_{d\in D_r}rd\le(1+\log b_0)\tau(a)b_0
             \le (1+\log b_0)|B|
\]
because $\tau(a)\le a\le |A|$. There are
$O(\sqrt{N\log(2N)})$ such integers, proving the total bound and
the unrestricted maximum. In each block the argument with
$\Psi_U(y)$ in Section~\ref{sec:upper} applies to \emph{all}
$d\in D_r$ with budget $N(1+\log N)$ instead of $N$. The extra
logarithm does not change the exponent $\theta$.
\end{proof}

\begin{theorem}[Running-time comparison]\label{th:time}
Fix any row of Table~\ref{tab:cost}, with $k$ fixed in the two
parametric rows. For every fixed $\eta\ge0$, the following are
equivalent for deterministic algorithms.
\begin{enumerate}
\item 3-SAT can be decided in time $2^{T^{\eta+o(1)}}$.
\item Explicit division in the indicated class can be decided in
time $2^{N^{\theta\eta+o(1)}}$.
\end{enumerate}
In item 2 one may replace decision by producing a quotient or
reporting failure, or by testing whether there is exactly one
quotient class. Replacing both problems by their exact counting
versions also gives an equivalence.
\end{theorem}
\begin{proof}
To justify substitution at variable query sizes, fix $\epsilon>0$.
On \emph{all} inputs of size at most $x$ the assumed Boolean solver
takes at most $C_\epsilon 2^{x^{\eta+\epsilon}}$ time, absorbing the
finitely many exceptions into the constant. By Lemma~\ref{lem:formulas}
each query has size at most $N^{\theta+\epsilon}$ for large $N$.
This gives the exponent $(\theta+\epsilon)(\eta+\epsilon)$ on $N$
inside the power of two. In the reverse direction the corresponding
exponent on $T$ is $(1/\theta+\epsilon)(\theta\eta+\epsilon)$.
Letting $\epsilon$ decrease to zero gives the stated bounds.
Polynomial factors add only logarithmic terms to the logarithm of
the running time, which are absorbed even for $\eta=0$.

For decision, test every factor. For counting, multiply the answers.
For search, find a model by fixing bits successively in each
satisfiable factor. To check for
another, force any one bit of a found model to its opposite and
test for satisfiability, trying every bit separately. An empty
solution set fails the uniqueness test.

Conversely, construct the parsimonious instance of
Theorem~\ref{th:size}. Since $N\le T^{1/\theta+o(1)}$, the stated
division time gives the claimed Boolean time. Search decides
existence. For uniqueness first add one model to $F$ by a switch
choosing either a satisfying assignment or the all-zero assignment
on a separate branch. The fan-in-two circuit and its equivalence
clauses cost $O(T)$ variables and clauses. The resulting instance
has exactly one quotient if and only if $F$ is unsatisfiable, so
negate the answer. Counting uses the original formula unchanged.
\end{proof}

In particular a fixed positive saving in the exponent $\theta$
would give a fixed positive saving in the corresponding Boolean
exponent. The comparison does not assert that either saving is
impossible. With the extra restrictions in Theorem~\ref{th:size} and
$\delta>0$, the same argument gives the forward bound on every
family meeting the promises. The reverse implication requires the
division algorithm to cover the attaining construction. For $\delta=0$ only the forward
algorithm is asserted.

\section{The complexity of division on trees of primes}\label{sec:diameter}

In this section an edge $pq$ of a simple graph represents one cycle
$C_{pq}$, with distinct odd primes as vertices. There are no other
cycles in the divisor. We explicitly indicate comparisons with
prime powers and the use of binary lists. All algorithms are
deterministic. A double star has two adjacent centres, each with
at least one leaf.

Use the canonical histogram certificate of
Section~\ref{sec:budget} for membership in $\NP$ and $\sharpP$.
Write $\mathrm{QP}$ for time $\exp((\log\ell)^{O(1)})$ on $\ell$ bits
and $\mathrm{FQP}$ for its function counterpart. A decision problem
is intermediate if it is in $\NP$, outside $\PP$, and not $\NP$-hard.
For counting use $\sharpP$, $\mathsf{FP}$ and $\sharpP$-hardness.
For intermediacy we always allow polynomial-time Turing reductions.
Each restricted problem is total. Malformed or out-of-class inputs
have answer no or count zero. Membership in each explicit input class
below is testable in polynomial time by reading the cycles, factoring
lengths by trial division and testing the indicated graph conditions.

\begin{theorem}[Tree diameter]\label{th:diam}
Consider explicit targets and divisors whose prime graph is a
connected tree of a fixed diameter $D$.
\begin{enumerate}
\item For $D=1,2$, decision, construction and exact counting take
polynomial time.
\item For $D=3$, decision is in $\PP$ if and only if 3-SAT takes
time $\ell^{O(\log\log\ell)}$. Exact counting is in $\mathsf{FP}$
if and only if counting 3-SAT takes that time. In each case the
division problem is intermediate exactly when the corresponding
Boolean time bound fails. In particular $\NP\not\subseteq\mathrm{QP}$
suffices for both conclusions.
\item For each fixed $D\ge4$, decision is $\NP$-complete and counting
is parsimoniously $\sharpP$-complete, with $N\le T^{3+o(1)}$.
\end{enumerate}
At diameter three, decision is in $\mathrm{QP}$ exactly if
$\NP\subseteq\mathrm{QP}$, and counting is in $\mathrm{FQP}$
exactly if $\sharpP\subseteq\mathrm{FQP}$. With
$\varphi=(1+\sqrt5)/2$, all three tasks take polynomial space and time
\[
             2^{\exp((\log\varphi+o(1))\log N/\log\log N)}.
\]
There is no polynomial-size count-scaling map from 3-CNF to this
diameter. The three parts and the additional diameter-three bounds
remain valid if the target periods must divide the divisor lcm.
\end{theorem}

We first prove the two outer cases. For the middle case,
Section~\ref{sec:smallcover} produces short formulas and
Section~\ref{sec:double} encodes formulas back into double stars.
Section~\ref{sec:golden} bounds the cost of solving a double star
directly.

\paragraph{One centre.}
Write $A=C_p P$ with $P$ a sum of distinct prime cycles coprime to $p$.
First solve $PZ=B$ using the prime-period argument in
Section~\ref{sec:upper}. In each block enumerate the polynomially many
intermediate histograms. For each, count the lifts through $Z=C_p X$
independently by rows. A positive row of length $t$ requires $p\mid t$.
If $p^2\mid t$, its multiplicity $m$ must be divisible by $p$ and
there is one lift. If $p\Vert t$, solve $x_{t/p}+p x_t=m$, with
$1+\lfloor m/p\rfloor$ choices. Different rows have disjoint preimages
because a period has just one image. Multiply over rows, sum within a
block, and multiply over blocks. Every quotient determines its own
$Z$, so this counts exactly. A witness is read from positive terms.

\paragraph{Connecting the stars.}
In the rank-two reduction replace the guard $G$ by a single new prime
$g_0$ in the intervals and their two layers. In the actual divisor
use two guard edges $g_0d_1,g_0d_2$ with fresh leaves $d_1,d_2$ in
place of the singleton. Join $g_0$ and all the data and auxiliary
roots by any tree on these centres, adding its edge periods to the
divisor before forming the target from the signed reference.
The new guard edges and all edges at $g_0$ annihilate the layer
differences by the guard equation. An edge between two ordinary roots
meets every $D_j$ and thus also annihilates each line vector.
The signed integral reference therefore has the same product as
the nonnegative half assignment. This gives an integral nonnegative
target even for an unsatisfiable formula. All its periods divide the
new divisor lcm.

A quotient involving a guard leaf $d_i$ would produce a period
involving both leaves via the other guard edge. This never happens in
the target. On the resulting leaf-free domain the projection through
$C_{g_0d_1}$ determines the $C_{g_0}$ projection by stripping $d_1$.
Thus the entire earlier converse still holds. Take a path of length
$D-2$ on the centres and attach any remaining centres to an internal
vertex of that path. As every centre has a leaf, the resulting tree
has diameter $D$. This works for every fixed $D\ge4$ once the number
of centres is sufficient. For smaller inputs increase the number of
trees to a fixed minimum, leaving all extra trees unused in the
routing. Keep their root factors in the line construction. The original
formula and its number of solutions are unchanged.
The increase in the state bound is subpolynomial.
Alternatively, make the centres a path. This gives hard caterpillars.
One can also take a star on the centres with hub $g_0$, and join $g_0$
to every remaining vertex. The new projections still annihilate every
difference and the guard-leaf argument is unchanged. The resulting
graph has diameter two and treewidth at most two. After removing $g_0$
it is a forest, so add $g_0$ to each bag of a width-one decomposition.
This explains the tree hypothesis in the statement. The role of the
graph depends on the problem. When the same edge products specify
cycle lengths of a permutation of bit positions, bounded treewidth
suffices to count its orbits on binary words in polynomial
time~\cite[Theorem~1]{orbits}. For division, even the star forests
of Theorem~\ref{th:main} have treewidth one.

\subsection{Small vertex covers and a compressed SAT instance}
\label{sec:smallcover}

The next argument applies to graphs with cycles as well. Fix a
constant $c$ and suppose the graph has a vertex cover $C$ of size
at most $c$. One can find such a cover by branching on the two ends
of an uncovered edge to depth $c$. A double star has $c=2$.

\paragraph{Few relevant primes.}
Put $J=\log N/\log\log N$ for large $N$. The deletion-minimal free
indices of Section~\ref{sec:upper} are products of minimal vertex
covers. An exponent above one cannot hit a squarefree anchor and
would be deleted. If $D'$ is such a cover, its product is at most
$b_0$, so $|D'|\le j$ for the largest $j$ with $j!\le b_0$.
In particular $j\le(1+o(1))J$.

Every vertex of $D'\setminus C$ has a neighbour in $C\setminus D'$.
Indeed, minimality gives an edge covered only at this vertex by
$D'$, and its other endpoint must be in $C$. All neighbours of
that endpoint lie in $D'$, so its degree is at most $j$.
This is the neighbourhood argument of~\cite[Lemma~10]{dm}, where
the reference cover is minimal. Here $C$ can be arbitrary. The
numerical scan thus keeps only primes in $C$ or adjacent to a
vertex of $C$ of degree at most $j$. Consequently
$|U|\le c(1+j)=O_c(J)$.

\paragraph{Short blocks, including powers.}
There are at most $\exp(O_c(J))$ integers up to $N$ supported on
$U$. For the at most $\sqrt J$ primes below $\sqrt J$, there are
at most $(1+\log_2 N)^{\sqrt J}=\exp(o(J))$ exponent vectors.
For the remaining primes the exponents sum to at most
$2\log N/\log J=O(J)$. The number of ways to distribute this budget
among $O_c(J)$ primes is at most $2^{O_c(J)}$ by stars and bars.
This argument permits arbitrary powers in the target.

Each independent block of Section~\ref{sec:upper} therefore has
at most $\exp(O_c(J))$ ordinary multiplicity fields, each bounded
by $b_0\le N$. Enumerating one block at a time gives time
$2^{\exp(O_c(J))}$ and polynomial space. The same bound holds for
each prime divisor of a positive answer, since it divides some
block count. Section~\ref{sec:obstruction} then excludes a
polynomial-size count-scaling map.

\paragraph{One formula per block.}
Perform the consistency tests and outside inversion of
Section~\ref{sec:upper}. Reject a fixed local $z^r_d$ outside the
integers in $[0,N]$. Any rejection can be represented by one
contradiction. For a block with $h$ inside indices give each $x_{re}$
a field of $\lceil\log_2(b_0+1)\rceil$ bits and reject values
above $b_0$. Check every prescribed sum
$z^r_d=\sum_{d\mid e}(e/d)x_{re}$, including the mass at $d=1$.
There are at most $h$ sums with at most $h$ terms each. Even on
rejected inputs the partial sums have $O(\log N)$ bits, since
$h\le N$. Schoolbook arithmetic gives a circuit of
$O(h^2\log^2(2N))$ gates of fan-in at most two.

Use an equivalence at every gate and force the output, giving
one satisfying extension per valid block vector. The resulting
3-CNF has bit length $\ell\le\exp(O_c(J))$, including variable
names. There are at most $N$ blocks. Their conjunction decides
existence and the product of their model counts is the exact answer.
This uses the short-query method of~\cite[Lemma~2.1 and
Corollary~8.1]{two}. A solver taking $\ell^{O(\log\log\ell)}$
time spends at most $\exp(O_c(J\log J))=N^{O_c(1)}$ per block.
For construction, fix the bits one by one using decision calls.

\paragraph{The same criterion for prime powers.}
For explicit inputs with $k(A)\le1$, first check for free indices.
If there are none, the domain $1\le t\le b_0$ admits at most one
rational solution. Test it directly for integrality and nonnegativity.
Otherwise every free index is divisible by every prime occurring in
$A$, since a prime power can only be hit at its own prime. The number
of such primes is at most $(1+o(1))J$ by the same factorial bound.
Taking them as $U$ gives the same short formulas. Conversely, expand
the parsimonious prime-square construction of~\cite[Corollaries~7--8]{division}
in $\exp(O(\log T\log\log T))$ bit time and apply the assumed
polynomial algorithm.
Thus polynomial-time explicit division on this class is equivalent
to 3-SAT time $\ell^{O(\log\log\ell)}$, and the analogous equivalence
holds for exact counting.

\subsection{Two centres and a local congruence}\label{sec:double}

We prove the lower side by a parsimonious reduction on binary lists
whose explicit expansion uses only $\exp(O(\log T\log\log T))$ states.
Both centres are fixed, $p=3$ and $q=5$. Let $L$ and $R$ be products
of disjoint sets of other odd primes, one set on each side, and take
\[
     A=C_{pq}+\sum_{\lambda\mid L,\ \lambda\ {\rm prime}} C_{p\lambda}
              +\sum_{\rho\mid R,\ \rho\ {\rm prime}} C_{q\rho}.
\]
All target periods will divide $pqLR$. Organize the four quotient
coefficients of periods $uv,puv,quv,pquv$ at a cell $u\mid L,v\mid R$
as $x_0,x_p,x_q,x_{pq}$. Define local quantities
\[
    M=x_0+p x_p+q x_q+pq x_{pq},\qquad
    a=x_q+p x_{pq},\qquad b=x_p+q x_{pq}.
\]
We prescribe an integral reference $M,a^0,b^0$ per cell. It defines
a signed histogram $X^0$ by $x_{pq}=0$, $x_q=a^0$, $x_p=b^0$,
$x_0=M-qa^0-pb^0$. Put $B=AX^0$.

\begin{lemma}\label{lem:double}
All signed integral preimages supported on divisors of $pqLR$ have the prescribed $M$ and the form
\[
   a_{uv}=a^0_{uv}+\alpha_u X_v,\qquad
   b_{uv}=b^0_{uv}+\beta_v Y_u,\qquad
   \alpha_u=(-1)^{\omega(L/u)}L/u,\quad
   \beta_v=(-1)^{\omega(R/v)}R/v
\]
with integral parameters $X_v,Y_u$. For any such parameters,
the nonnegative lifts are independent at the cells and indexed by
integers $w$ with
\[
     w\ge0,\quad a-pw\ge0,\quad b-qw\ge0,\quad
                      M-qa-pb+pq w\ge0 .
\]
\end{lemma}
\begin{proof}
The projection through $C_{pq}$ fixes $M$. Through $C_{p\lambda}$,
the two layers according to presence of $q$ have aggregates $a$
and $M-qa$. For each $u$ missing $\lambda$ the first layer fixes
$a_{uv}+\lambda a_{\lambda u,v}$ and the other gives no additional
information. Thus the differences at all $u$ are determined by
$X_v$ at $u=L$, giving exactly $\alpha_u X_v$ independent of the order
of removing prime factors. The same derivation for $q\rho$ gives
$\beta_v Y_u$. These projection conditions are sufficient, as adding
the projections gives the original product. Finally $w=x_{pq}$ fixes
the other three coefficients as in the inequalities, bijectively.
\end{proof}

\paragraph{A small constraint system.}
Use Boolean column variables $X_v$ and row variables $0\le Y_u\le h_u$
where $h_u\in\{1,2\}$. A row has a common bad bit $\eta_u$.
Each cell of that row can forbid at most one pair
\[
                        (X_v,Y_u)=(\eta_u,j_{uv}).
\]
This form suffices for parsimonious 3-SAT. To make two columns
complementary, use two rows with $h_u=1$, one per bad bit.
In each row put forbidden index zero in the first column and one
in the second. Equal bits leave one row with no value. Unequal bits
determine each of the two row variables uniquely.
Start with complementary columns for each original variable and
its negation. Any new private copy of either can be obtained by
enforcing complementarity with the other column.

For a clause padded to three positions use a row with $h_u=2$,
bad bit one, and indices $0,1,2$. Index $j$ should mean that the first
true literal occurs at $j$. Forbid this index if that literal is
false, or if any earlier literal is true. Each of these at most six
conditions uses a separate fresh column carrying the indicator of
that event, fixed by the preceding complement gadget. Repeated
literals cause no conflict. Exactly one index is possible for a
satisfied clause and none for an unsatisfied one.
Given a satisfying original assignment, all new variables are determined. The numbers of rows
and columns are $O(T)$. Use the preprocessing of
Section~\ref{sec:budget} for an empty clause or a variable-free
conjunction. Thus at least one column is active, even in the
exceptional cases.

\paragraph{Addressing the rows and columns.}
Here it is useful to compress the binary reduction before expanding it.
Let $H=\Theta(T)$ exceed the numbers of active rows and columns. Choose
integers $1\le t<s$ such that $\binom st\ge H$ and
\[
 m_*=s+t\le\frac{\log H}{\log\varphi}+O(\log\log(H+2)).
\]
Indeed $\sum_{s+t=m_*}\binom st=F_{m_*+1}$ counts paths of total
length $m_*$ using steps of lengths one and two, with $F_0=0,F_1=1$.
Search by increasing $m_*=s+t$, trying every $1\le t<s$ at each
step. The excluded endpoints contribute at most two and there are
at most $m_*+1$ terms. Thus $F_{m_*+1}>H(m_*+1)+2$ suffices.
Since $F_{m_*+1}=\Theta(\varphi^{m_*})$, it is enough to take
$m_*=(\log H+2\log\log H)/\log\varphi+O(1)$ with suitable rounding.
Enlarge $H$ to a fixed minimum if needed. The Fibonacci sum
selects row and column addresses simultaneously.

Use the first $s$ primes at least seven for $R$, and the next $s+2$
for $L$. Use distinct divisors with $t$ primes as active columns.
Use rows with $t$ or $t+1$ primes, choosing $\alpha_u>0$ for bad bit
one and $\alpha_u<0$ for bad bit zero. Each row level has capacity at
least $\binom st$. In particular $L,R$ are unused indices. For every
active cell, $L/u$ has at least one more prime than $R/v$, all larger,
so that
\[
   D=|\alpha_u|\ge 7|\beta_v|,\qquad
                   qD\ge p(2|\beta_v|+q-1).
\]

\paragraph{Boundary cells.}
When both indices are unused set $M=a^0=b^0=0$.
This forces all unused parameters to zero, since every unused row
meets an unused column and conversely.
On an unused row and active column take $b^0=0$, so $b=0$ after this substitution,
$a^0=\max(0,-\alpha_u)$ and $M=q|\alpha_u|$.
With $w=0$ the constraint $0\le a\le|\alpha_u|$ is exactly
$X_v\in\{0,1\}$. On an active row and unused column let $a^0=0$, so $a=0$,
$b^0=h_u\max(0,-\beta_v)$ and $M=p h_u|\beta_v|$.
This enforces $0\le Y_u\le h_u$. Every allowed boundary lift is unique.

\paragraph{Active cells.}
Write $D=|\alpha_u|$. Take $a^0=\max(0,-\alpha_u)$.
Thus $a=D$ if $X_v=\eta_u$ and $a=0$ otherwise. Put
\[
       b^0=h_u\max(0,-\beta_v)+\delta,\qquad 0\le\delta<q.
\]
At a forbidden-pair cell choose $\delta$ so that $b\equiv q-1\pmod q$
at $Y_u=j_{uv}$. This occurs at no other allowed value since $q$
is prime, $q\nmid\beta_v$ and $h_u<q$. At an unrestricted cell set
$\delta=0$. Define
\[
   M=qD+pc,\qquad
   c=\begin{cases}
     q-2&\text{at a forbidden-pair cell},\\
     q-1&\text{otherwise}.
   \end{cases}
\]
Always $0\le b\le 2|\beta_v|+q-1$, hence $pb\le qD$.
If $a=0$ the only lift uses $w=0$ and is feasible.
If $a=D$, the last inequality in Lemma~\ref{lem:double} becomes
$b-qw\le c$. Together with $b-qw\ge0$ this forces
$w=\lfloor b/q\rfloor$, which respects $pw\le D$ by $pb\le qD$.
Feasibility is therefore exactly $b\bmod q\le c$, as required.
This is the step that both reads a forbidden pair and prevents
extra multiplicities in the count.

\paragraph{Target validity and cost.}
Set all parameters to zero. Even if a forbidden pair occurs,
a nonnegative rational lift exists, using $w=b/q$ in active cells
with $a=D$ and zero otherwise. The signed integral reference and
this rational lift give the same product. Thus $B$ has nonnegative
integral coefficients, and its mass is positive.
All nonnegative preimages of this target have periods dividing $pqLR$, so
Lemma~\ref{lem:double} and the boundary cells prove the exact
bijection.

There are polynomially many cells, since only $O(\log T)$ primes
are used. With the first available primes in the indicated order,
$\log(pqLR)=O(\log T\log\log T)$. All coefficients have the same
bit bound, including signed intermediate sums. The binary construction
has polynomial bit cost. Membership for this binary family follows
from the fixed $C_{15}$ anchor. A candidate quotient period mapping under $C_{15}$ to
a listed target length $r$ must be among $r,r/3,r/5,r/15$.
Keep only integers with the correct lcm. List the target lengths
in increasing order and use the displayed order within each row. Each candidate
determines its $r$ and the ratio, so fixed-width multiplicities give
one accepting certificate per class. A field of
$\lceil\log_2(|B|+1)\rceil$ bits suffices, and multiplying the
binary lists and comparing all nonzero terms takes polynomial bit
time. For centres $3,5$ the input
restriction can be checked by division and deterministic primality
tests~\cite{aks}. Verify distinct lengths, positive coefficients,
one cycle per edge and divisibility of each target length into the
divisor lcm, whose bit length is at most the sum of the input
lengths in bits.
Consequently this binary subfamily is $\NP$-complete and
parsimoniously $\sharpP$-complete.

Expansion costs at most $\exp(O(\log T\log\log T))$ states and bit time.
Thus a quasipolynomial algorithm on explicit double stars would solve
3-SAT in quasipolynomial time, and exact counting would do the same
for counting 3-SAT. The converse implications follow from membership.
The expansion is quasipolynomial, so this reduction by itself gives
no explicit NP-hardness statement for diameter three.

\begin{corollary}\label{cor:binarydouble}
In binary cycle lists, division and exact counting are respectively
$\NP$-complete and parsimoniously $\sharpP$-complete even for
double stars with centres $3$ and $5$, one cycle per edge, and
target periods dividing the divisor lcm.
For explicit double stars, the polynomial-time decision criterion is
precisely deterministic 3-SAT time $\ell^{O(\log\log\ell)}$ on inputs
of bit length $\ell$ with explicit variable declarations.
The counting analogue uses counting 3-SAT and
the same time bound. Both criteria continue to hold for every fixed
upper bound of at least two on the vertex-cover number.
\end{corollary}
\begin{proof}
The binary claims follow from the preceding proof. For necessity of
the source time bounds, expand the binary reduction and run the
polynomial algorithm. Sufficiency follows from
Section~\ref{sec:smallcover}.
\end{proof}

\paragraph{Why hardness would imply polynomial time.}
The short-query principle is due to Allender and
Kouck\'y~\cite[Theorem~5.1(3)]{ak}. For two cycles it gives
\cite[Theorem~1.1(i)]{two}. We spell it out for the present
functions, since oracle calls may be adaptive and replies can be
large integers.

Suppose a polynomial-time oracle algorithm solves 3-SAT using
explicit double-star division, or counts 3-SAT assignments using
the corresponding counting oracle. On an input of $m$ bits each
oracle query has polynomial length. A valid query therefore has
$N\le m^{O(1)}$ states. Answer invalid queries by no or zero. By
Section~\ref{sec:smallcover} a valid reply requires at most
polynomially many formulas, each of bit length at most
\[
           \exp(O(\log m/\log\log m))\le\lfloor\sqrt m\rfloor
\]
for all sufficiently large $m$. Constant-size queries are included
by enlarging the cutoff. Evaluate the formulas recursively and
conjoin the answers or multiply the counts. Even before a possible
zero factor, the partial product has bit length at most one plus
the sum of the declared variable counts. Answer each query before
resuming the oracle algorithm. Induction on input length gives
exactly its original sequence of replies, even for adaptive queries.

Use exhaustive search below the cutoff. The worst running time on
inputs of at most $m$ bits satisfies
$R(m)\le m^d(1+R(\lfloor\sqrt m\rfloor))$ for some constant $d$.
Induction with any exponent greater than $2d$ gives polynomial time.
Thus Turing hardness implies $\PP=\NP$ for decision or
$\sharpP\subseteq\mathsf{FP}$ for counting. The reverse implications
are immediate since a polynomial-time oracle machine may ignore its
oracle.

\paragraph{Consequences.}
If the respective time bound in Corollary~\ref{cor:binarydouble}
fails, the corresponding collapse is impossible. The problem is also
outside $\PP$ or $\mathsf{FP}$ by the corollary, proving intermediacy
by membership. If the bound holds, the problem is polynomial-time.
In particular $\NP\not\subseteq\mathrm{QP}$ implies failure of both
bounds, since positivity of the count decides 3-SAT. All these
arguments apply also to the lcm-restricted double stars, to graphs
with vertex-cover number at most any fixed $c\ge2$ and to the
prime-power family of Section~\ref{sec:smallcover}. The necessary
time bounds use the hard subfamilies. They need not hold for every
subclass.

\paragraph{The precise expansion cost.}
The target has $|B|=|A|\sum_{u,v}uvM_{uv}$ states.
In an active column, $uvM=O(Lv)$ both at active cells and on the
boundary. For an unused column with active row it is $O(Ru)$.
Elsewhere the mass is zero. Each such product uses at most $m_*+2$
primes of size $O(m_*\log m_*)$~\cite{rs}. There are $2^{O(m_*)}$
cells and $|A|$ is polynomial in $m_*$. Thus
\[
  \log N\le m_*(\log m_*+\log\log m_*+O(1))
      \le(1/\log\varphi+o(1))\log T\log\log T.
\]
Only the active rows and columns require this care. Bounding every
cell by a full multiple of $LR$ would waste the leading constant.

The convergence rate can be seen in this particular construction.
For nonexceptional formulas with at least one active column $v$,
the unused row $u=L$ has $M_{L,v}=q$, so $N\ge qLv$.
Here $Lv$ is a product of $m_*+2$ distinct primes. By the
$j$th-prime bounds~\cite{rs} their product has logarithm at least
$m_*(\log m_*+\log\log m_*-O(1))$. Sum $\log j$ over all indices
and use $\log\log j\ge\log\log m_*-O(1)$ for $j\ge\sqrt{m_*}$.
Also $H\le\binom st\le F_{m_*+1}$, so
$m_*=\log T/\log\varphi+O(\log\log T)$. Consequently
\[
  \log N=\frac{\log T}{\log\varphi}
       \bigl(\log\log T+\log\log\log T+O(1)\bigr).
\]
The second term explains the slow approach to the leading constant.
This estimate concerns the chosen addresses only.

\paragraph{Two disjoint stars.}
One may even omit $C_{pq}$ in the reduction. Under the remaining
projections the parameters for $a,b$ still have the same form.
The equations for $M$ now allow a difference $\alpha_u\beta_v Z$,
by imposing the two sets of recurrences successively. On unused
row and column pairs the reference mass is zero. There are unused
rows of both signs, namely $L$ and $L/\lambda$ for any prime
$\lambda\mid L$, since $t+1\le s$. Nonnegativity at these rows
in column $R$ forces $Z=0$. Everything else is unchanged.
The explicit time criteria therefore hold even for the disjoint
union of two stars. In the binary model one can ensure a constant
anchor by assigning the leaf seven to the $5$-side, as above.
The possible ratios in the certificate are then the divisors of $35$.
This last binary membership argument concerns the subclass containing
that fixed anchor.

\begin{corollary}[One instance with the same count]\label{cor:tags}
For unrestricted explicit targets the following divisor families
are pairwise equivalent under parsimonious polynomial-time many-one
reductions.
\begin{itemize}
\item Double stars and, for each fixed $c\ge2$, graphs with vertex-cover
number at most $c$ in the edge model.
\item All divisors with $k(A)\le1$ and the smaller family
$C_4+\sum_{j=1}^D C_{p_j^2}$ with $D\ge1$ distinct odd primes $p_j$.
\end{itemize}
\end{corollary}
\begin{proof}
Compress a source instance as in Section~\ref{sec:smallcover}
to formulas $F_i$. Use a contradiction for an invalid input
and a one-model formula for an empty product. Their model counts
multiply to the desired answer.

We can encode all the formulas with a \emph{common} destination
divisor $A'$. Give every formula the same number of variables by
padding to one above the maximum with fresh variables forced true.
Replace any empty clause by the negation of a forced variable, add
tautologies to mention unused variables and repeat literals to fill
short clauses. This preserves the counts. For a double star choose
the same $H$ large enough for every layout and use the same primes
and address parameters. For prime squares, the construction
of~\cite[Corollary~7]{division} uses
$D=6\lceil\log_2(2n+1)\rceil+2$ and the first $D$ odd primes for
$n$ variables. Both constructions produce targets $B_i$ whose
periods divide the lcm of $A'$. With $\ell$ the maximum padded
formula length we still have $\ell\le\exp(O_c(J))$. Thus even the
expanded cost $\exp(O(\log\ell\log\log\ell))$ per instance is
polynomial in $N$, with constant-size cases understood separately.

We now use the idea of separating and rescaling periods
as in~\cite[Lemmas~2 and~8]{bcpr}, here in the direction of
combining instances. Choose distinct fresh odd primes $t_i$
coprime to this lcm and set
\[
                  B'=\sum_i C_{t_i}B_i .
\]
A polynomial sieve suffices by~\cite{rs}, since both the number of
excluded primes and the number of tags are polynomial. The new target has $\sum_i t_i|B_i|$
states, polynomial in the source size. Each target period carries exactly one tag,
to exponent one. Multiplying by any divisor cycle leaves the tag
exponents unchanged. Thus every quotient splits uniquely as
$\sum_i C_{t_i}X_i$ with tag-free $X_i$. On tag-free cycles
multiplication by $C_{t_i}$ just multiplies lengths by $t_i$.
Consequently $A'X_i=B_i$ for each $i$, and every tuple of such
quotients works. This proves equality of counts, including zero.
\end{proof}

\paragraph{Restricting target periods.}
Now require every target period to divide the lcm of the divisor
periods in its own instance. This rules out the fresh tags used above.

\begin{corollary}[One-way reduction]\label{cor:lcm-asymmetry}
Under this restriction on both instances, there is a parsimonious
polynomial-time many-one reduction from divisors with $k(A)\le1$ to
double stars. No reverse map to one instance of polynomial size can
make the output count a positive integer multiple of the input count
whenever the latter is positive.
\end{corollary}
\begin{proof}
\emph{From prime powers to double stars.}
Apply Section~\ref{sec:smallcover}. If no free index exists, test the
unique rational candidate, if any, and use a fixed formula with the
resulting count zero or one. Use a contradiction for invalid inputs
or failed consistency tests.

Otherwise take all divisor primes as $U$. Every quotient period
divides a target period, so it is supported on $U$. All fields with
outside part $r>1$ must therefore vanish. Check the corresponding
blocks at zero. Only the block $r=1$ can contribute a choice.
Encode it by one formula, using a one-model formula for an empty
product. Since $|U|=O(J)$, its bit length is $\ell\le\exp(O(J))$.
The construction of Section~\ref{sec:double} gives one double star
satisfying the restriction with the same count. Even the explicit expansion costs
only $\exp(O(J\log J))=N^{O(1)}$, with constant-size cases handled
directly. No new prime tag is needed.

\emph{From double stars to prime powers.}
We construct a double star with exactly $2^m$ quotient classes using
only polynomially many states in $m$. For $m\ge2$ split the first
$m$ primes greater than five into two nonempty sets of leaves
at centres $3$ and $5$. Write $P$ for their union and $L,R$ for
their respective products as in Section~\ref{sec:double}. Put
\[
 X^0=\sum_{\lambda\in P} C_\lambda(3C_5+5C_3),
 \qquad B=AX^0 .
\]
All target periods divide $15LR$. The state count is
$|A|(1+30\sum_{\lambda\in P}\lambda)=O(m^4\log^2 m)$ by~\cite{rs}.

Every quotient period divides $15LR$, so Lemma~\ref{lem:double}
applies. The $m$ cells with $uv\in P$ have $(M,a^0,b^0)=(30,3,5)$.
All other cells have zero mass. Each column contains a zero-mass
cell, namely $(1,1)$ for $v=1$ and $(L,v)$ otherwise, since $Lv$
then has at least two distinct prime factors. The same holds for
each row, using $(1,1)$ or $(u,R)$. In a zero-mass cell
nonnegativity forces all four multiplicities to vanish. Since
$a^0=b^0=0$ there and $\alpha_u,\beta_v$ are nonzero, every
$X_v$ and $Y_u$ is zero. Each active cell now allows exactly
$w=0,1$, independently. After stripping its leaf prime the two
choices are $3C_5+5C_3$ and $C_{15}+15C_1$. This gives $2^m$ classes.

Now consider a restricted instance on $S$ states with
$k(A')\le1$. Its count has bit length $S^{o(1)}$. If no free
index exists there is at most one quotient. Otherwise there are
$O(\log S/\log\log S)$ divisor primes, and every quotient period
is supported on them. Section~\ref{sec:smallcover} bounds the
\emph{total} number of fields by $\exp(O(\log S/\log\log S))$,
each with $O(\log S)$ bits. For $S$ polynomially bounded in $m$,
the count thus has $m^{o(1)}$ bits. Every positive integer multiple
of $2^m$ needs at least $m+1$ bits.
\end{proof}

The obstruction concerns counts in a single output instance.
It does not exclude decision reductions or Turing reductions.

\subsection{The golden-ratio bound for double stars}\label{sec:golden}

We return to arbitrary explicit targets and allow arbitrary odd prime
centres $p,q$. We prove an upper time bound
\[
           2^{\exp((\log\varphi+o(1))\log N/\log\log N)}
\]
for the three tasks. Partition periods into groups using as tag $d$ the
exact product of all powers outside the divisor primes and all full
prime powers of exponent at least two at divisor primes. Multiplication
by a squarefree anchor preserves the tag. Strip $d$ from periods of
that group, replacing each anchor $C_c$ by
$\gcd(c,d)C_{c/\gcd(c,d)}$. The remaining quotient periods are squarefree
and bounded by $b=\lfloor b_0/d\rfloor$. They use only the remaining
divisor primes. Only tags in the target can be used. The solutions
across tags combine independently.

In each tag find a signed rational reference on this restricted
domain, rejecting inconsistency. If stripping produces a fixed point
then the preimage is unique by the projection argument. If a centre
is removed and the other survives, the central edge gives a singleton
at the surviving centre. Its incident edges add no further kernel
constraints, since $C_eC_s=sC_e$ for $s\mid e$. The other side gives
only singletons. Hence it suffices to match the singleton projections
of the reference, which can be done in polynomial time by
Section~\ref{sec:upper}. The same proof applies on the restricted
divisor-closed domain because the inverse transform only uses multiples
inside the domain, and every index outside has value zero.
If there are no remaining free indices simply check the reference.

Suppose both centres remain. Let $L,R$ now denote the products
of the remaining leaves. Extend the rational reference by
zero on all ordinary periods beyond the numerical cutoff. The rational version of Lemma~\ref{lem:double}
applies, with rational differences from the reference.
The case of empty leaf groups uses the same formula with empty
product one. A singleton $p$ from a removed leaf fixes all the $a$'s
and hence the $X$'s, and likewise $q$ fixes the $Y$'s.
For an admissible cell we must also check integrality of $M,a,b$.
Constraints on $w$ include setting any forbidden ordinary field to
zero. These are linear inequalities or equalities in one integer
and an admissible interval can be counted directly.

Assume $L\ge R$ by exchanging sides if necessary. If $Lv>b$, cell
$(L,v)$ vanishes identically, forcing $X_v=0$. Otherwise guess the
integral value of $a_{L,v}$ in $[0,N]$, determining $X_v$.
Given these choices each row is independent. If $uR>b$ take $Y_u=0$,
and otherwise try each integral $b_{u,R}$ in $[0,N]$ to determine $Y_u$.
Respect singleton restrictions throughout. Multiply lift counts within
each row, sum over that row's trials, multiply the row totals and finally
sum over the guessed columns. Obtain a witness by recording successful
choices. Omitted cells with $uv>b$ have both parameters zero and need
no processing. One can find all relevant cells by scanning $uv\le b$
and splitting the prime factors, without looping over the full grid.
All reference calculations, products of primes and counts have polynomial
bit cost, by the earlier estimates.

Write $s=\omega(R),t=\omega(v)$. Every guessed column satisfies
$s!t!\le Rv\le Lv\le N$. Since $s!t!\ge\lfloor(s+t)/2\rfloor!^2$,
we have $s+t\le J'=(1+o(1))\log N/\log\log N$.
Each prime selected for $v$ consumes budget twice, in $R$ and in $v$.
The same counting argument bounds the periods contributing to one
heavy row in~\cite[proof of Lemma~A.2]{rank}. Here the number of
columns to guess simultaneously is at most
\[
 \sum_{i+j\le J'}\binom ij
      =\sum_{m=0}^{\lfloor J'\rfloor}F_{m+1}
      =\varphi^{J'+O(1)} ,
\]
where invalid binomial coefficients are zero. Raising $N+1$ to this
bound and allowing polynomial overhead proves the stated time bound
in polynomial space and completes Theorem~\ref{th:diam}.

\paragraph{What the constant implies.}
The expansion just proved satisfies
$\log N\le(1/\log\varphi+o(1))\log T\log\log T$.
Substituting this bound into the increasing function
$\log N/\log\log N$ shows that replacing $\log\varphi$ in the
algorithm by any $0<c<\log\varphi$ would give 3-SAT time
$2^{T^{c/\log\varphi+o(1)}}$ for decision, or the corresponding
counting 3-SAT time for exact counting. This comparison alone
does not establish optimality of the constant.

\section{Checks and remaining questions}\label{sec:end}

\paragraph{Finite checks.}
The \href{https://github.com/nuuttikuosa/mathematics-research-artifacts/tree/050dc02c1a85605804622f007482683711e97b6e/prime-factors-state-costs}{GitHub package (commit \texttt{050dc02})}
contains all eleven programs and their expected outputs.
The tests use cycle histograms. Exact elimination in the two-line
example gives 30 columns, rank 28 and two quotient classes.
We checked 102 formula layouts and obtained $8,4,7,0$ solutions
in four tests with three roots and three primes per anchor.
In 300 pruning cases, each of the 7,350 surviving leaves was
necessary for its witness. The numerical scan agrees with the
free-index test on 18,180 signed basis products. Block formulas
match direct counts for 10,516 targets.

The double-star tests cover 5,760 cells and 1,296 cases of tagging
and numerical cutoffs with the central edge. After deleting isolated
vertices, the neighbourhood test passes for all 2,213,362 pairs of
a cover and a minimal cover across the 32,767 nonempty edge sets on
six labelled vertices. Direct enumeration checks 78 combinations of
tagged targets, 50 with count zero. For both a double star and a
prime-square divisor, repeating a tag gives three solutions where
distinct tags give four.

For Corollary~\ref{cor:lcm-asymmetry}, enumeration gives $2^m$
classes for $2\le m\le5$ with the first $h$ leaves at $3$ and the
rest at $5$, for every $1\le h<m$. With both leaves $7,11$ at $3$,
the graph is a star and the count rises from four to $144$.
These checks do not establish asymptotic bounds.

\paragraph{Scope.}
The jump from $5/2$ to $7/3$ concerns the minimum worst-case
state cost of encoding a count in one division instance.
A decision-only reduction need not carry any prescribed prime
divisor in its answer. Can it use substantially fewer states?
For the tree problem, can one improve the double-star upper bound
by exploiting the row congruences without guessing the columns?
The consequences above specify what such improvements would imply
for the corresponding Boolean problems.


\begingroup
\small
\begin{thebibliography}{99}
\setlength{\itemsep}{2.8pt}\setlength{\parsep}{0pt}\setlength{\parskip}{0pt}
\bibitem{ak} E. Allender and M. Kouck\'y.
Amplifying lower bounds by means of self-reducibility.
\emph{Journal of the ACM} 57(3), 2010.
\href{https://doi.org/10.1145/1706591.1706594}{Publisher}.
\href{https://people.cs.rutgers.edu/~allender/papers/amplifying.pdf}{Author version}.
\bibitem{dpvc} E. Angel, E. Bampis, B. Escoffier and M. Lampis.
Parameterized Power Vertex Cover.
\emph{Discrete Mathematics \& Theoretical Computer Science}
20(2), article 10, 2018.
\href{https://dmtcs.episciences.org/en/articles/4256/download}{Article}.
\bibitem{bcpr} F. Bridoux, C. Crespelle, T. H. D. Phan and A. Richard.
Dividing sum of cycles in the semiring of functional digraphs.
\emph{Natural Computing} 25, article 11, 2026.
\href{https://doi.org/10.1007/s11047-026-10065-w}{Publisher}.
\href{https://arxiv.org/abs/2504.11943v2}{Preprint}.
\bibitem{dm} P. Damaschke and L. Molokov. The union of minimal hitting sets:
Parameterized combinatorial bounds and counting.
\emph{Journal of Discrete Algorithms} 7 (2009), 391--401.
\href{https://doi.org/10.1016/j.jda.2009.01.003}{Publisher}.
Numbering follows the
\href{https://www.cse.chalmers.se/~ptr/hskernel.pdf}{author version}.
\bibitem{division} N. Kuosa. Division of Explicit Finite Dynamical Systems
Is NP-Complete. \href{https://hexagonmath.org/2611.00886v2}{Hexagon 2611.00886v2},
2026. See especially Lemma 2 and Sections 3--4.
\bibitem{factor} N. Kuosa. The Complexity of Factoring Sums of Cycles.
\href{https://hexagonmath.org/2611.01191v1}{Hexagon 2611.01191v1}, 2026.
\bibitem{two} N. Kuosa. Division by Two Cycles in Binary and Explicit
Representations. \href{https://hexagonmath.org/2611.01091v1}{Hexagon 2611.01091v1},
2026.
\bibitem{rank} N. Kuosa. Sharp Arithmetic Rank Bounds and Exact
Quasipolynomial Counting for Explicit Permutation Division.
\href{https://hexagonmath.org/2612.01496v1}{Hexagon 2612.01496v1}, 2026.
\bibitem{orbits} N. Kuosa. Counting Word Orbits of One Permutation.
Deterministic approximation, exact weights and bit-flip quotients.
\href{https://hexagonmath.org/2612.01819v1}{Hexagon 2612.01819v1}, 2026.
\bibitem{zeta} P. Kaski, J. Kohonen and T. Westerb\"ack.
Fast M\"obius inversion in semimodular lattices and ER-labelable posets.
\emph{Electronic Journal of Combinatorics} 23(3), P3.26, 2016.
\href{https://doi.org/10.37236/5998}{Publisher}.
\bibitem{rankin} R. A. Rankin. The difference between consecutive prime numbers.
\emph{Journal of the London Mathematical Society} 13, 242--247, 1938.
\href{https://doi.org/10.1112/jlms/s1-13.4.242}{Publisher}.
\bibitem{aks} M. Agrawal, N. Kayal and N. Saxena. PRIMES is in P.
\emph{Annals of Mathematics} 160, 781--793, 2004.
\href{https://annals.math.princeton.edu/2004/160-2/p12}{Publisher}.
\bibitem{rolland} M. Rolland.
\emph{Des unrolls aux syst\`emes dynamiques totaux et partiels~:
algorithmes de r\'esolution et \'enum\'erations des (in)\'equations
polynomiales}. PhD thesis, Aix-Marseille Universit\'e, 2026.
NNT 2026AIXM0179.
\bibitem{rs} J. B. Rosser and L. Schoenfeld. Approximate formulas for
some functions of prime numbers. \emph{Illinois Journal of Mathematics}
6, 64--94, 1962. \href{https://doi.org/10.1215/ijm/1255631807}{Publisher}.
\bibitem{valiant} L. G. Valiant. The complexity of enumeration and
reliability problems. \emph{SIAM Journal on Computing} 8, 410--421,
1979. \href{https://doi.org/10.1137/0208032}{Publisher}.
\end{thebibliography}
\endgroup
\end{document}